\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Akbulut--Kirby pairs with a relation and their cyclic levels},
 pdfauthor={Fereydoun Memarzanjany},pdfsubject={Andrews--Curtis multiplication costs},
 pdfkeywords={Andrews--Curtis moves, Akbulut--Kirby presentations, Miller--Schupp presentations, Baumslag--Solitar pivots, free products, cyclic levels, central quotients, multiplication cost, formal verification}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\AK}{\mathrm{AK}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\ac}{\sim_{\mathrm{AC}}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\bigast}{\mathop{\text{\Large$\ast$}}}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rank}

\begin{document}
\raggedbottom

\title[Akbulut--Kirby pairs and cyclic levels]{Akbulut--Kirby pairs with a relation and their cyclic levels}
\author{Fereydoun Memarzanjany}

\date{2 January 2027}

\begin{abstract}
Let $a,b$ belong to any group. If a word with nonzero exponent sum in some variable evaluates to the identity on $(a,b)$, then for every integer $n$ ordinary Andrews--Curtis moves carry $(a^n b^{-(n+1)},aba(bab)^{-1})$ to $(a,b)$. The hypothesis is equivalent to rational abelianization rank below two for the subgroup they generate. For nonzero second exponent sum, imposing $a^n b^{-1}a^{-(n+1)}b=1$ makes the image of $a$ torsion. Otherwise we interchange the letters and change the index. At index three in the free group our sufficient tests fail, leaving reachability open. In $C_N*\mathbb{Z}$, counting only row multiplications, the limit along primes equals the minimum free-group cost after replacing the first generator by a positive power in both endpoints. The supremum over all finite levels equals the original free-group cost. For a marked row in the three-strand braid group, the supremum over finite central orders likewise recovers the cost with fixed or optimized padding.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A balanced presentation has equal numbers of generators and relators. Let $F_m = F(x_1,\dots,x_m)$ be free on the ordered basis $(x_1,\dots,x_m)$. Andrews and Curtis~\cite[\S1, pp.~192--193]{AC1965} asked whether every $m$-tuple of words normally generating $F_m$ can be carried to $(x_1,\dots,x_m)$ by finite sequences of row inversions, row multiplications, and conjugations of individual rows. A stable variant permits adjoining and deleting fresh generator--relator pairs~\cite[Problem~5.10 and Remark~(2), p.~309]{BKR2026}, \cite[pp.~1--2]{Lackenby2026}. Both conjectures remain open for $m \ge 2$. Among two-generator candidates, the family introduced by Akbulut and Kirby~\cite[p.~375, (B) and p.~383]{AK1985}, in the convention of Miasnikov and Myasnikov~\cite[Examples~(3)--(4), arXiv p.~2]{MM2001} as
\begin{equation}\label{eq:ak-free}
  \AK(n) = \bigl(x^n y^{-(n+1)},\ x y x (y x y)^{-1}\bigr) \in F(x,y)^2 \qquad (n \in \Z),
\end{equation}
reduces to $(x,y)$ for $n \in \{-3,-2,-1,0,1,2\}$ (for $n=0,-1$ one row is already $y^{-1}$ or $x^{-1}$; for $n=1,-2$ direct substitution suffices; and for $n=2$, hence also $n=-3$ by symmetry, see~\cite[Theorem~1.1, arXiv p.~3]{MM2001}), whereas neither an ordinary nor a stable trivialization is known for $n \ge 3$. In particular, the proof of~\cite[Theorem~1.4]{MMS2002} relies on an incorrect Wirtinger relation, the initial stable claim of Shehper et al.\ was withdrawn in~\cite[Section~9 and Appendix~F, p.~54]{Shehper2024}, and the automated derivation in~\cite[arXiv v1, Section~3]{Lisitsa2025} links an intermediate pair to $\AK(3)$ without trivializing that intermediate pair.

When a normally generating tuple in $F_m$ ($m \ge 2$) is projected to a finite quotient or to a soluble quotient, its image always reaches the projected basis~\cite[Theorem~1.1 and Corollary~1.3, arXiv pp.~2--4]{BLM2005}, \cite[Proposition~1.2 and Theorem~1.3, arXiv p.~3]{Guyot2018}; see also Myasnikov~\cite[pp.~491--495]{Myasnikov1984}. Generalized and relative Andrews--Curtis problems in non-free groups admit counterexamples~\cite[Theorems~A--B]{SadofschiCosta2026}, \cite[Theorem~A]{Barez2026}. This contrast raises two concrete questions for the Akbulut--Kirby family outside finite and soluble quotients:
\begin{enumerate}
\item Under what algebraic condition on an arbitrary pair of elements $(a,b)$ in an arbitrary group $G$---possibly infinite, nonsoluble, and not generated by $\{a,b\}$---does the evaluated pair $\AK_n(a,b)$ reduce to $(a,b)$ by ordinary fixed-rank moves in $G^2$?
\item Along the infinite, nonsoluble cyclic free-product levels $\Gamma_N = C_N * \Z = \langle a,b \mid a^N = 1\rangle$ ($N \ge 2$), where $\AK_n(a,b)$ reduces to $(a,b)$ at every finite $N$, how much does bounded multiplication cost at large orders $N$ detect about free-group reducibility of $\AK_n(x,y)$?
\end{enumerate}

To state both answers unambiguously, we fix our move conventions and evaluated words before presenting the main theorems.

\begin{definition}\label{def:moves}
Let $G$ be any group and $m \ge 1$ an integer.
\begin{enumerate}
\item An \emph{ordinary move} on an ordered $m$-tuple $R = (R_1,\dots,R_m) \in G^m$ leaves every entry $R_l$ ($l \neq i$) unchanged and replaces a single entry $R_i$ ($1 \le i \le m$) by $R_i^{-1}$ (\emph{inversion}), by $R_i R_j$ for some index $j \neq i$ (\emph{positive right multiplication}), or by $g R_i g^{-1}$ for some $g \in G$ (\emph{conjugation}). We write $R \ac S$ in $G^m$ if a finite, possibly empty sequence of ordinary moves carries $R$ to $S$. Neither row transpositions, ambient automorphisms, nor generator--relator stabilizations are primitive moves. When $G = F_m = F(x_1,\dots,x_m)$, we call $R \in F_m^m$ \emph{ordinarily trivial} if $R \ac (x_1,\dots,x_m)$.
\item For $a,b \in G$ and $n,p,q,k \in \Z$, define the evaluated words and ordered pair
\begin{gather}
  P_n(a,b) = a^n b^{-(n+1)}, \qquad T(a,b) = a b a (b a b)^{-1} = a b a b^{-1} a^{-1} b^{-1},\nonumber\\
  \AK_n(a,b) = \bigl(P_n(a,b),\, T(a,b)\bigr) \in G^2, \qquad D_n(a,b) = a^n b^{-1} a^{-(n+1)} b,\label{eq:pivot-words}\\
  B(p,q,k; a,b) = a^p b a^q b^{-1} a^k b^{-1}, \qquad \kappa(a,b) = [a, b a b^{-1}],\nonumber
\end{gather}
where $[u,v] = u v u^{-1} v^{-1}$, and write $\ncl{S}_G$ for the normal closure of $S \subseteq G$ in $G$. When $a,b$ are clear from context we write $P_n, T, D_n, B(p,q,k)$. In $F_2 = F(x,y)$ we write $\AK(n) = \AK_n(x,y)$.
\item Let $\varepsilon_x, \varepsilon_y \colon F(x,y) \to \Z$ be the exponent-sum homomorphisms defined on generators by $\varepsilon_x(x) = 1$, $\varepsilon_x(y) = 0$ and $\varepsilon_y(x) = 0$, $\varepsilon_y(y) = 1$. For $a,b \in G$, let $\mathrm{ev}_{a,b} \colon F(x,y) \to G$ be the evaluation homomorphism sending $(x,y) \mapsto (a,b)$, and write $r(a,b) = \mathrm{ev}_{a,b}(r)$ for $r \in F(x,y)$. A \emph{relation on $(a,b)$ in $G$} is a word $r \in F(x,y)$ with $r(a,b) = 1$ in $G$; its \emph{height} is $\varepsilon_y(r) \in \Z$.
\end{enumerate}
\end{definition}

\subsection*{Ambient exponent relations, single-pivot torsion, and fixed-pivot lists}

Our first theorem answers Question~(1) for every integer $n$ without assuming that $\{a,b\}$ generates $G$, that $G$ is finite or soluble, or that either element has finite order in $G$.

\begin{theorem}\label{thm:relation-ak}
Let $G$ be a group and $a,b \in G$. Suppose there exists $r \in F(x,y)$ such that $r(a,b) = 1$ in $G$ and either $\varepsilon_x(r) \neq 0$ or $\varepsilon_y(r) \neq 0$. Then
\begin{equation}\label{eq:ak-reaches-ab}
  \AK_n(a,b) \ac (a,b) \qquad \text{in } G^2 \text{ for every } n \in \Z.
\end{equation}
Equivalently, setting $H = \langle a,b \rangle \le G$, the existence of such a relation holds if and only if $\rk_{\Q}(H_{\ab} \otimes_{\Z} \Q) < 2$. Moreover, for each fixed $n \in \Z$ and each fixed word $r \in F(x,y)$ with $(\varepsilon_x(r),\varepsilon_y(r)) \neq (0,0)$, there is one finite sequence of ordinary move instructions with conjugators written as words in $\{a^{\pm 1}, b^{\pm 1}\}$ that carries $\AK_n(a,b)$ to $(a,b)$ in every group $G$ and on every pair $(a,b) \in G^2$ satisfying $r(a,b) = 1$.
\end{theorem}

\begin{corollary}\label{cor:finite-order}
Let $G$ be a group and $a,b \in G$. If $a^N = 1$ or $b^N = 1$ in $G$ for some integer $N \ge 1$, then $\AK_n(a,b) \ac (a,b)$ in $G^2$ for every $n \in \Z$. In particular, this holds for the canonical generators of every cyclic free-product level $\Gamma_N = C_N * \Z = \langle a,b \mid a^N = 1 \rangle$ ($N \ge 1$) and on infinite-order noncommuting pairs such as the generators of $\langle a,b \mid a^2 = b^3 \rangle$.
\end{corollary}

In Theorem~\ref{thm:relation-ak}, the rank condition applies strictly to the generated subgroup $H = \langle a,b \rangle$: a larger ambient group $G \supsetneq H$ may have abelianization of arbitrary rational rank while still containing the moves of $H^2$. Conversely, any quotient homomorphism $\varphi \colon F(x,y) \to G$ capable of separating $\AK(n)$ from $(x,y)$ under ordinary moves must inject $F(x,y)_{\ab} \cong \Z^2$ into $\langle \varphi(x),\varphi(y) \rangle_{\ab}$ with trivial kernel. Notice also that killing \emph{both} rows of $\AK_n(a,b)$ in $G$ always collapses the images of $a$ and $b$ to $1$ (Remark~\ref{rem:two-row-vacuity}), so torsion in the two-row quotient is vacuous and cannot supply the hypothesis of Theorem~\ref{thm:relation-ak}. Instead, the mechanism behind Theorem~\ref{thm:relation-ak} kills \emph{only} the single Baumslag--Solitar pivot row $D_n(a,b)$~\cite[pp.~199--201]{BS1962} (after reversing letters and changing the index if needed), transports powers of $a$ across the ambient relation, and lifts the resulting single-quotient commutation back to ordinary moves in $G^2$. The same single-pivot quotient also governs the presentations of Miller and Schupp~\cite[Corollary~3]{MS1999} under explicit generation and normal-closure hypotheses.

\begin{theorem}\label{thm:single-pivot}
Let $G$ be a group, $a,b \in G$, and $n \in \Z$. Put $Q_n = G/\ncl{D_n(a,b)}_G$, write $A,B$ for the images of $a,b$ in $Q_n$, and set $C = B A B^{-1} \in Q_n$.
\begin{enumerate}
\item \emph{Height-relation torsion.} If some $r \in F(x,y)$ satisfies $\varepsilon_y(r) \neq 0$ and $r(a,b) = 1$ in $G$, then $A$ has finite order in $Q_n$. Specifically, $A = 1$ in $Q_n$ when $n \in \{0,-1\}$, and $\ord_{Q_n}(A)$ divides $\bigl|(n+1)^{|\varepsilon_y(r)|} - n^{|\varepsilon_y(r)|}\bigr|$ when $n \notin \{0,-1\}$.
\item \emph{Commutator criteria.}
\begin{enumerate}
\item If $\kappa(a,b) = [a, b a b^{-1}] \in \ncl{D_n(a,b)}_G$ (equivalently $A C = C A$ in $Q_n$), then $\AK_n(a,b) \ac (a,b)$ in $G^2$.
\item Assume in addition that $\langle a,b \rangle = G$ and $w \in \ncl{a}_G$. If $[u,v] \in \ncl{D_n(a,b)}_G$ for all $u,v \in \ncl{a}_G$ (equivalently $\ncl{A}_{Q_n}$ is abelian), then $\bigl(D_n(a,b),\, b^{-1} w\bigr) \ac (a,b)$ in $G^2$.
\end{enumerate}
\item \emph{Single-pivot torsion and index one.} If $A$ has finite order in $Q_n$ (in particular if $a^N = 1$ in $G$ for some $N \ge 1$), then $\AK_n(a,b) \ac (a,b)$ in $G^2$, and whenever $\langle a,b \rangle = G$ and $w \in \ncl{a}_G$ one also has $\bigl(D_n(a,b),\, b^{-1} w\bigr) \ac (a,b)$ in $G^2$. At index $n = 1$, every $G$ with $\langle a,b \rangle = G$ and every $w \in \ncl{a}_G$ satisfy $\bigl(D_1(a,b),\, b^{-1} w\bigr) \ac (a,b)$ without any torsion or commutator hypothesis.
\end{enumerate}
\end{theorem}

Holding the pivot row $D_n(a,b)$ (or a torus row $a^m b^{-n}$) fixed at both endpoints yields finite modular classifications for structured partner rows. Section~\ref{sec:forms} establishes the general crossing and bounded-list theorems (Lemma~\ref{lem:crossing-residue} and Propositions~\ref{prop:pattern-finite}--\ref{prop:torus-finite}) and proves the following dichotomy for three-exponent partners $B(p,q,k; a,b) = a^p b a^q b^{-1} a^k b^{-1}$ together with the free-group breakdown of both sufficient tests at index three.

\begin{theorem}\label{thm:index-three}
The following statements hold for the three-exponent family and the index-three pivot:
\begin{enumerate}
\item For every group $G$, all $a,b \in G$, and all $n,p,q,k,p',q',k' \in \Z$, if $(n+1) \mid (p'-p)$ and $n \mid (q'-q)$, then $\bigl(B(p,q,k),\, D_n\bigr) \ac \bigl(B(p',q',k'),\, D_n\bigr)$ in $G^2$; in particular $\AK_n(a,b) \ac \bigl(B(-(2n+1),2n+1,0),\, D_n\bigr)$. For $n \in \{1,2\}$ and all $p,q,k \in \Z$, one has $\bigl(B(p,q,k),\, D_n\bigr) \ac (a,b)$ in $G^2$.
\item In the free group $F_2 = F(x,y)$, write $\bar{p} = p \bmod 4 \in \{0,1,2,3\}$ and $\bar{q} = q \bmod 3 \in \{0,1,2\}$. For all $p,q,k \in \Z$:
\begin{enumerate}
\item if $(\bar{p},\bar{q}) \notin \{(1,1),(3,2)\}$, then $\bigl(B(p,q,k; x,y),\, D_3(x,y)\bigr) \ac (x,y)$ in $F_2^2$;
\item if $(\bar{p},\bar{q}) \in \{(1,1),(3,2)\}$, then $\bigl(B(p,q,k; x,y),\, D_3(x,y)\bigr) \ac (x,y)$ holds if and only if $\AK(3) \ac (x,y)$ in $F_2^2$.
\end{enumerate}
\item In $F_2 = F(x,y)$, the free basis $(x,y)$ satisfies no nontrivial relation and the image of $x$ in $F_2/\ncl{D_3(x,y)}_{F_2}$ has infinite order; moreover,
\begin{equation}\label{eq:residual-nonmem}
  \kappa(x,y) = [x, y x y^{-1}] \notin \ncl{D_3(x,y)}_{F_2}.
\end{equation}
Since both $x$ and $y x y^{-1}$ lie in $\ncl{x}_{F_2}$,~\eqref{eq:residual-nonmem} simultaneously witnesses the failure of the hypothesis of Theorem~\ref{thm:single-pivot}\textup{(2)(a)} and the abelian-normal-closure hypothesis of Theorem~\ref{thm:single-pivot}\textup{(2)(b)} at $n = 3$. Neither the failure of the ambient exponent-relation and pivot-torsion criteria nor the failure of these pivot-quotient commutator criteria decides ordinary (or stable) Andrews--Curtis triviality of $\AK(3)$, which remains open.
\end{enumerate}
\end{theorem}

\subsection*{Quantitative multiplication costs across cyclic levels}

Corollary~\ref{cor:finite-order} guarantees that at every finite cyclic level $\Gamma_N = C_N * \langle b \rangle = \langle a,b \mid a^N = 1 \rangle$ ($N \ge 2$), the pair $\AK_n(a,b)$ reduces to $(a,b)$ by finitely many ordinary moves, even though $\Gamma_N$ is infinite and contains nonabelian free subgroups. To measure what short reductions in $\Gamma_N$ imply about the free group $\Gamma_\infty = F(a,b)$, we count row multiplications while treating inversions and arbitrary ambient conjugations as free.

\begin{definition}\label{def:costs}
Fix $n \in \Z$. For integers $N \ge 2$, let $\Gamma_N = C_N * \langle b \rangle = \langle a,b \mid a^N = 1 \rangle$, and set $\Gamma_\infty = F(a,b)$. In an ordinary move sequence on $\Gamma_N^2$ ($2 \le N \le \infty$), charge $0$ for row inversions and row conjugations by arbitrary elements of $\Gamma_N$, and charge $1$ for each positive right multiplication $R_i \mapsto R_i R_j$ ($i \neq j$), taking $\infty$ for the minimum over an empty set of paths.
\begin{enumerate}
\item The \emph{ordered multiplication cost} $d_n(N) \in \Z_{\ge 0} \cup \{\infty\}$ is the minimum total cost in $\Gamma_N^2$ from $\AK_n(a,b)$ to $(a,b)$.
\item The \emph{flexible multiplication cost} $c_n(N) \in \Z_{\ge 0} \cup \{\infty\}$ is the minimum total cost in $\Gamma_N^2$ from $\AK_n(a,b)$ to any pair of the form $(a^{\pm 1}, a^i b^{\pm 1} a^j)$ or $(a^i b^{\pm 1} a^j, a^{\pm 1})$ with $i,j \in \Z$.
\item For each integer $r \ge 1$, let $F(x,b)$ be free on $(x,b)$. The \emph{power-substituted ordered cost} $g_{n,\mathrm{ord}}(r) \in \Z_{\ge 0} \cup \{\infty\}$ is the minimum multiplication cost in $F(x,b)^2$ (allowing arbitrary conjugators in $F(x,b)$, including words using individual letters $x$) from $\AK_n(x^r,b)$ to $(x^r,b)$; the \emph{power-substituted flexible cost} $g_{n,\mathrm{flex}}(r) \in \Z_{\ge 0} \cup \{\infty\}$ is the corresponding minimum in $F(x,b)^2$ to any pair $(x^{\pm r}, x^i b^{\pm 1} x^j)$ or $(x^i b^{\pm 1} x^j, x^{\pm r})$ with arbitrary $i,j \in \Z$. Thus $g_{n,\mathrm{ord}}(1) = d_n(\infty)$ and $g_{n,\mathrm{flex}}(1) = c_n(\infty)$.
\end{enumerate}
\end{definition}

Because right multiplication by an inverted donor $R_j^{-1}$ is simulated by inverting $R_j$ before and after multiplying, allowing signed right slides $R_i \mapsto R_i R_j^{\pm 1}$ at cost~$1$ gives the exact same functionals $d_n, c_n, g_{n,\mathrm{ord}}, g_{n,\mathrm{flex}}$. At every $2 \le N \le \infty$, one has $c_n(N) \le d_n(N)$, and $c_n(N) < \infty$ holds if and only if $d_n(N) < \infty$ (Section~\ref{sec:upper}), though $c_n$ and $d_n$ can take distinct finite values (Example~\ref{ex:endpoint-gap}). Section~\ref{sec:checks} identifies the qualitative and quantitative results proved in Lean.

\begin{theorem}\label{thm:budget-test}
Fix $n \in \Z$ and let $(f,g)$ denote either $(d_n, g_{n,\mathrm{ord}})$ or $(c_n, g_{n,\mathrm{flex}})$. For any integer budget $k \ge 0$, define
\begin{equation}\label{eq:budget-consts}
  t = 3k + 4, \qquad R = 3^t, \qquad D = 2(1 + |n|)R, \qquad L = \lcm(1,2,\dots,2R).
\end{equation}
\begin{enumerate}
\item If $N > D$ and $f(N) \le k$, then $g(r) \le k$ for some integer $1 \le r \le R$, realized by the same ordered sequence of charged recipient and donor row choices. Conversely, for every $r \ge 1$, $g(r) \le k$ implies $f(M) \le k$ for every integer $M \ge 2$ with $\gcd(M,r) = 1$.
\item For all integers $N,M > D$ satisfying $\gcd(N,L) = \gcd(M,L)$, one has $f(N) \le k$ if and only if $f(M) \le k$, with transport preserving the list of charged row choices.
\item If $N > D$ and $L \mid N$, then $f(N) \le k$ if and only if $f(\infty) = g(1) \le k$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:budget-test} reveals that at any fixed budget $k$, the set $\{N \ge 2 : f(N) \le k\}$ is periodic above $D$ with period $L$, and either lies entirely in $[2,D]$ or contains every prime $p > D$. Passing to $N \to \infty$ separates prime levels from highly divisible levels and yields our second quantitative main theorem.

\begin{theorem}\label{thm:level-limits}
Fix $n \in \Z$ and let $(f,g)$ denote either $(d_n, g_{n,\mathrm{ord}})$ or $(c_n, g_{n,\mathrm{flex}})$.
\begin{enumerate}
\item \emph{Prime limit and global supremum.} In $\Z_{\ge 0} \cup \{\infty\}$,
\begin{equation}\label{eq:two-limits}
\begin{aligned}
  \liminf_{N \to \infty} f(N) &= \lim_{\substack{p \to \infty \\ p\ \mathrm{prime}}} f(p) = \min_{r \ge 1} g(r),\\
  \limsup_{N \to \infty} f(N) &= \sup_{N \ge 2} f(N) = g(1) = f(\infty).
\end{aligned}
\end{equation}
In particular, $\AK(n) \ac (x,y)$ holds in $F(x,y)^2$ if and only if $f(N_m)$ stays bounded along the tower $N_m = \lcm(1,2,\dots,m)$ ($m \ge 2$).
\item \emph{Growth and density dichotomy.} If $\min_{r \ge 1} g(r) = \infty$, then every $N \ge 2$ satisfies
\begin{equation}\label{eq:log-lower}
  f(N) \ge \frac{\log_3\!\bigl(N/(2(1+|n|))\bigr) - 4}{3}.
\end{equation}
If $\min_{r \ge 1} g(r) < \infty$ while $g(1) = \infty$, then $f(N)$ is bounded on a set of positive natural density containing all sufficiently large primes and diverges along $N = m!$ and along $N_m = \lcm(1,\dots,m)$. For each fixed $k \ge 0$, the set $\{N \ge 2 : f(N) \le k\}$ has rational natural density $\frac{1}{L}\sum_{d \in \mathcal{D}_k}\varphi(L/d)$ (Proposition~\ref{prop:density-decidability}), equal to $1$ if and only if $g(1) \le k$.
\item \emph{Explicit linear upper bounds for $\AK(3)$ at odd coprime levels.} For every integer $s \ge 1$ and $\eta \in \{+1,-1\}$, put $N = 4s + \eta$ and $u = -\eta s$, so $4u \equiv 1 \pmod N$. Then
\begin{equation}\label{eq:ak3-upper}
  c_3(N) \le s + 6, \qquad d_3(N) \le s + 6 + |1 - u|.
\end{equation}
\end{enumerate}
\end{theorem}

For $\AK(3)$ we do not know whether $\min_{r\ge1}g(r)=g(1)$. At $r>1$ the target $(x^r,b)$ generates a proper subgroup, yet conjugators may use $x$. The bounds~\eqref{eq:ak3-upper} grow with $N$ and decide neither uniform boundedness nor optimality. Section~\ref{sec:multi} extends Theorems~\ref{thm:budget-test} and~\ref{thm:level-limits}(1) to arbitrary $s$-tuples of words in $F_m$ when any nonempty subset of basis letters is made cyclic of order $N$, uniformly across any fixed or arbitrary number of fresh infinite cyclic generator--relator pairs appended at both ends (Theorem~\ref{thm:multi-padded}), and shows that at budget $k$ at most $k$ spare rows suffice under that marked padding convention (Proposition~\ref{prop:k-spares}).

Theorem~\ref{thm:central-levels} treats a different family of quotients.
Keep the braid relation, prescribe the central order and compare a single
power row with a generator, returning every spare to its original position.
The cost over the braid group equals the supremum of these costs. Here
the central coordinate must agree modulo six with a nonabelian projection.

\subsection*{Relation to prior work and companion studies}

The ordinary reduction $(P_n,T) \ac (D_n,T)$ in Lemma~\ref{lem:ak-to-pivot} adapts the free-group equivalence between Akbulut--Kirby and Miller--Schupp presentations given by Myasnikov, Myasnikov, and Shpilrain~\cite[Proposition~1.3, arXiv p.~5]{MMS2002} and Shehper et al.~\cite[Section~3.5]{Shehper2024} to arbitrary evaluated pairs and all $n \in \Z$. As noted above, the finitary and soluble theorems of Borovik, Lubotzky, and Myasnikov~\cite[Theorem~1.1 and Corollary~1.3]{BLM2005} and Guyot~\cite[Proposition~1.2 and Theorem~1.3]{Guyot2018} apply to the projected normally generating tuple and projected basis (their abelianizations are Nielsen equivalent since the exponent matrix is unimodular) (and may be applied inside $H = \langle a,b \rangle$ whenever $H$ itself is finite or soluble), whereas Theorem~\ref{thm:relation-ak} is specific to $\AK_n(a,b)$ and holds in arbitrary groups $G$ whenever $\rk_{\Q}(H_{\ab} \otimes_{\Z} \Q) < 2$, including infinite nonsoluble free products such as $C_N * \Z$.

Miller and Schupp~\cite[Lemma~2]{MS1999} already use power transport and coprimality after imposing a partner of height one up to sign. The crossing ratio also occurs, up to reciprocal convention, in the modular homomorphism~\cite[\S2, p.~483]{Levitt2007}. Woldegebriel and Aregai~\cite[Theorem~10, Corollary~11 and \S\S12.1--12.4]{WA2026} use height-zero transport and a height-one step, count cyclically reduced sign patterns up to HNN conjugacy and give low-index reductions at stable length at most three. A related signed divisor reduction already occurs in~\cite{Softspace}. We claim no priority for these steps. Proposition~\ref{prop:pattern-finite} bounds a list allowing pinches, without distinguishing its classes. Theorem~\ref{thm:single-pivot}(1) uses arbitrary nonzero \emph{second} exponent sum in an existing ambient relation, before lifting through a single pivot to ordinary moves. A relation with only first sum nonzero is handled here by the reversal in Lemma~\ref{lem:derived}(3). Indeed $D_3$ itself has first sum $-1$ and second sum zero, yet $x$ has infinite order in the group defined by $D_3$ alone (Proposition~\ref{prop:residual}).

For the algorithmic step we use Dahmani and Guirardel~\cite[Theorem~3, arXiv p.~4]{DG2010}. For broader results on free products see~\cite[Theorems~7.2--7.3, arXiv p.~2]{CRK2011} and~\cite[Theorem~7.1]{Sela2010}. For other complexity measures and group actions see~\cite[Theorem~A]{Bridson2015} and~\cite[Theorem~2.1]{GM2025}.

Several unpublished companion manuscripts share background with this work. \emph{Ordinary Andrews--Curtis moves, quantitative stabilization costs, and proved limitations of tests}, Lemmas~6.8--6.9 and Proposition~6.10, uses odd maps on syllables in an infinite cyclic factor and deletion of unused spare rows. Here finite cyclic factors require control of involutions, prescribed values, denominators and congruences as the order varies. \emph{Sharp Andrews--Curtis costs in nilpotent quotients} concerns a different tower and a varying family of inputs. Here we recover the free multiplication cost for each fixed input by taking a supremum over cyclic free products. For independent cyclic orders and power substitutions see \emph{Bounded Andrews--Curtis paths along one or several powers}, Theorem~6.1. Its independent scalings do not supply the residue constraint in Theorem~\ref{thm:central-levels}. We give the argument here in full.

\section{Methodology}\label{sec:methods}

The mathematical arguments in Sections~\ref{sec:pivot}--\ref{sec:multi} are self-contained written proofs relying only on the explicitly cited literature. Section~\ref{sec:checks} records the exact correspondence with two separate Lean~4 developments and describes deterministic Python scripts used for finite cross-checks. No theorem in this paper relies on an unprinted computation log.

\subsection*{Research scope}
This research forms part of Fereydoun Memarzanjany's project on the Andrews--Curtis problem. Sections~\ref{sec:pivot}--\ref{sec:multi} give the written proofs. Section~\ref{sec:checks} identifies the results checked in Lean and describes the computational tests.

\subsection*{AI systems and division of roles}
The project records attribute the following contributions.
\begin{enumerate}
\item Anthropic Claude Opus~5.5 and~5.6 contributed proof search and formalization for the fifteen targets in \lean{Frontier.BSPivot} and \lean{Frontier.PivotForms}, together with exploratory cost calculations. The braid analysis used Claude Opus~5.6.
\item Google Gemini~4 Carbon contributed the consolidated exposition, literature notes and Python checks.
\item OpenAI GPT-6.3 Astra via Codex contributed the three results in \lean{Frontier.\allowbreak PivotRelation}, the six cyclic cost proofs and additional tests in Lean, the explicit level paths, the signed recording and syllable arguments, marked padding and the central quotient comparison in Theorem~\ref{thm:central-levels}. Its work also included source comparisons, proof checking, the ordered endpoint construction in Example~\ref{ex:endpoint-gap}, and tests of the donor signs, mixed conjugators and prescribed heights.
\end{enumerate}

\subsection*{Formal verification scope, data access, and limits}
The two local Lean comparisons cover separate collections of results. Table~\ref{tab:lean-map} lists the eighteen qualitative targets. Section~\ref{sec:checks} describes the six cost targets and the separate controls for Example~\ref{ex:endpoint-gap}. The rank criterion, uniform instructions, explicit order divisor, independent infinite-order argument, qualitative move counts and all results in Section~\ref{sec:multi} are written deductions. The supporting Lean sources, test scripts and logs have no public package identifier.

The softspace-math citation credits Aquarius Lab and Merlin Numa. The public Zenodo record is version 1.0.0, DOI 10.5281/zenodo.25551609. The signed divisor statement at the cited lines was read in a local copy identified as version 1.0.1. This paper cites that work and includes none of its files.

\section{Ordinary Move Calculus and Single-Pivot Reductions}\label{sec:pivot}

We begin by deriving the basic two-row rules from the three elementary ordinary moves of Definition~\ref{def:moves}(1). Throughout this section $G$ denotes an arbitrary group.

\begin{lemma}\label{lem:derived}
Let $G$ be a group.
\begin{enumerate}
\item \emph{Signed and left slides, symmetry, and row swap.} On $G^m$ ($m \ge 2$), replacing $R_i$ by $R_i R_j^{-1}$ ($j \neq i$) takes $3$ ordinary moves, and replacing $R_i$ by $R_j^{\pm 1} R_i$ takes at most $4$ ordinary moves. Consequently $\ac$ is an equivalence relation on $G^m$. On $G^2$, every pair $(r,s)$ satisfies $(r,s) \ac (s,r)$ in $8$ conjugation-free ordinary moves ($3$ positive right multiplications and $5$ inversions).
\item \emph{Normal-closure quotient rule.} Let $(r,s) \in G^2$ and $r' \in G$. If the images of $r$ and $r'$ are conjugate in $G/\ncl{s}_G$, then $(r,s) \ac (r',s)$ in $G^2$. Similarly, if the images of $s$ and $s'$ are conjugate in $G/\ncl{r}_G$, then $(r,s) \ac (r,s')$ in $G^2$.
\item \emph{Letter reversal on $\AK_n$.} For all $a,b \in G$ and every $n \in \Z$, one conjugation of row~$1$ by $a^{-n}$ and one inversion of row~$2$ yield
\begin{equation}\label{eq:ak-turn}
  \AK_n(a,b) \ac \AK_{-(n+1)}(b,a) \qquad \text{in } G^2.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For the quotient rule compare the free-group ACM move in~\cite[\S1.2, arXiv pp.~2--3]{PU2019}.
For~(1), inverting $R_j$, right-multiplying $R_i$ by row~$j$, and inverting row~$j$ back replaces $R_i$ by $R_i R_j^{-1}$ while restoring every other entry. Since $R_j^{\pm 1} R_i = R_j^{\pm 1}(R_i R_j^{\pm 1})R_j^{\mp 1}$, a signed right multiplication followed by conjugation of row~$i$ by $R_j^{\pm 1}$ performs left multiplication. Each elementary move is therefore reversible: inversion is self-inverse, conjugation by $g$ is inverted by conjugation by $g^{-1}$, and $R_i \mapsto R_i R_j$ is inverted by $R'_i \mapsto R'_i R_j^{-1}$. Hence $\ac$ is symmetric as well as reflexive and transitive. On $G^2$, the explicit eight-move sequence
\begin{align*}
  (r,s) &\mapsto (rs, s) \mapsto \bigl((rs)^{-1}, s\bigr) \mapsto \bigl((rs)^{-1}, s(rs)^{-1}\bigr) = \bigl((rs)^{-1}, r^{-1}\bigr)\\
        &\mapsto (rs, r^{-1}) \mapsto (rs, r) \mapsto \bigl((rs)^{-1}, r\bigr) = (s^{-1}r^{-1}, r)\\
        &\mapsto (s^{-1}, r) \mapsto (s, r)
\end{align*}
uses only positive right multiplications and inversions and swaps the two rows.

For~(2), suppose the images of $r$ and $r'$ are conjugate in $G/\ncl{s}_G$. Choose $g \in G$ such that $g r g^{-1}$ and $r'$ have equal image modulo $\ncl{s}_G$; then $r' = (g r g^{-1}) h$ for some $h \in \ncl{s}_G$. Write $h = \prod_{\nu=1}^k c_\nu s^{\eta_\nu} c_\nu^{-1}$ with $k \ge 0$, $c_\nu \in G$, and $\eta_\nu \in \{\pm 1\}$. Conjugate row~$1$ by $g$ to reach $(g r g^{-1}, s)$. For $\nu = 1,\dots,k$ in turn, convert row~$2$ from $s$ to $c_\nu s^{\eta_\nu} c_\nu^{-1}$ (invert if $\eta_\nu = -1$, then conjugate by $c_\nu$), right-multiply row~$1$ by row~$2$, and restore row~$2$ to $s$ (conjugate by $c_\nu^{-1}$, then invert if $\eta_\nu = -1$). At the end of these $k$ stages, row~$1$ equals $(g r g^{-1}) h = r'$ and row~$2$ is restored to $s$. The symmetric statement on row~$2$ follows identically (or by~(1)).

For~(3), conjugating $P_n(a,b) = a^n b^{-(n+1)}$ by $a^{-n}$ gives
\[
  a^{-n}\bigl(a^n b^{-(n+1)}\bigr)a^n = b^{-(n+1)} a^n = b^{-(n+1)} a^{-((-(n+1))+1)} = P_{-(n+1)}(b,a),
\]
while inverting $T(a,b) = a b a (b a b)^{-1}$ gives $T(a,b)^{-1} = b a b (a b a)^{-1} = T(b,a)$.
\end{proof}

Notice that Lemma~\ref{lem:derived}(2) is strictly an endpoint principle: row~$2$ undergoes temporary conjugations and inversions while supplying factors from $\ncl{s}_G$ and returns to $s$ only after each factor has been multiplied into row~$1$.

\newpage\begin{lemma}\label{lem:ak-to-pivot}
For every group $G$, all $a,b \in G$, and every $n \in \Z$, one has
\begin{equation}\label{eq:pivot-step}
\begin{aligned}
  \AK_n(a,b) = \bigl(P_n(a,b),\, T(a,b)\bigr) &\ac \bigl(D_n(a,b),\, T(a,b)\bigr),\\
  \bigl(D_n(a,b),\, b^{-1}\bigr) &\ac (a,b)
\end{aligned}
\end{equation}
in $G^2$.
\end{lemma}

\begin{proof}
Write $\bar{a},\bar{b}$ for the images of $a,b$ in $G/\ncl{T(a,b)}_G$. Since $\bar{a}\bar{b}\bar{a} = \bar{b}\bar{a}\bar{b}$, multiplying on the left by $\bar{b}^{-1}$ and on the right by $\bar{a}^{-1}$ yields $\bar{b}^{-1}\bar{a}\bar{b} = \bar{a}\bar{b}\bar{a}^{-1}$, and inverting gives $\bar{b}^{-1}\bar{a}^{-1}\bar{b} = \bar{a}\bar{b}^{-1}\bar{a}^{-1}$. Raising both sides to the integer power $n+1 \in \Z$ gives $\bar{b}^{-1}\bar{a}^{-(n+1)}\bar{b} = \bar{a}\bar{b}^{-(n+1)}\bar{a}^{-1}$. Multiplying on the left by $\bar{a}^n$ shows that
\[
  \bar{a}\, P_n(\bar{a},\bar{b})\, \bar{a}^{-1} = \bar{a}^n \bigl(\bar{a}\bar{b}^{-(n+1)}\bar{a}^{-1}\bigr) = \bar{a}^n \bar{b}^{-1} \bar{a}^{-(n+1)} \bar{b} = D_n(\bar{a},\bar{b})
\]
in $G/\ncl{T(a,b)}_G$. Hence $P_n(a,b)$ and $D_n(a,b)$ become conjugate modulo $\ncl{T(a,b)}_G$, and Lemma~\ref{lem:derived}(2) proves the first equivalence in~\eqref{eq:pivot-step}. For the second, killing $b^{-1}$ sends $b$ to $1$ and therefore sends $D_n(a,b) = a^n b^{-1} a^{-(n+1)} b$ to $a^{-1}$ modulo $\ncl{b^{-1}}_G$. By Lemma~\ref{lem:derived}(2), $(D_n(a,b), b^{-1}) \ac (a^{-1}, b^{-1})$, and two inversions reach $(a,b)$.
\end{proof}

In the single-pivot quotient $Q_n = G/\ncl{D_n(a,b)}_G$, the images $A,B$ of $a,b$ satisfy $A^n B^{-1} A^{-(n+1)} B = 1$, which may be written equivalently in any of the four forms
\begin{equation}\label{eq:bs-transport}
\begin{aligned}
  B A^n B^{-1} &= A^{n+1}, & B^{-1} A^{n+1} B &= A^n,\\
  A^{n+1} B &= B A^n, & A^n B^{-1} &= B^{-1} A^{n+1}.
\end{aligned}
\end{equation}
We now prove the commutator criteria of Theorem~\ref{thm:single-pivot}(2) (\lean{oneCommutator} and \lean{millerSchuppCriterion}) together with the unconditional index-one reduction of Theorem~\ref{thm:single-pivot}(3) (\lean{oneTwo}).

\begin{proposition}\label{prop:commutator-criteria}
Let $G$ be a group, $a,b \in G$, and $n \in \Z$, and let $A,B$ denote the images of $a,b$ in $Q_n = G/\ncl{D_n(a,b)}_G$ with $C = B A B^{-1}$.
\begin{enumerate}
\item If $\kappa(a,b) = [a, b a b^{-1}] \in \ncl{D_n(a,b)}_G$, then $\AK_n(a,b) \ac (a,b)$ in $G^2$.
\item If $\langle a,b \rangle = G$, $w \in \ncl{a}_G$, and $[u,v] \in \ncl{D_n(a,b)}_G$ for all $u,v \in \ncl{a}_G$, then $\bigl(D_n(a,b),\, b^{-1} w\bigr) \ac (a,b)$ in $G^2$.
\item If $\langle a,b \rangle = G$ and $w \in \ncl{a}_G$, then $\bigl(D_1(a,b),\, b^{-1} w\bigr) \ac (a,b)$ in $G^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By~\eqref{eq:bs-transport}, $C^n = B A^n B^{-1} = A^{n+1}$, while $B^{-1} C B = A$ gives $B^{-1} C^{n+1} B = A^{n+1} = C^n$. Inverting both sides yields $B^{-1} C^{-(n+1)} B = C^{-n}$; multiplying on the right by $B^{-1}$ and on the left by $C^{n+1}$ gives
\begin{equation}\label{eq:cb-conj}
  C^{n+1} B^{-1} C^{-(n+1)} = C^{n+1}\bigl(C^{-n} B^{-1}\bigr) = C B^{-1} \qquad \text{in } Q_n.
\end{equation}
The hypothesis $\kappa(a,b) \in \ncl{D_n(a,b)}_G$ means $A C = C A$ in $Q_n$, so the image of $T(a,b) = a(b a b^{-1})a^{-1} b^{-1}$ in $Q_n$ is $A C A^{-1} B^{-1} = C B^{-1}$. By~\eqref{eq:cb-conj}, $T(a,b)$ and $b^{-1}$ have conjugate images in $Q_n$. Combining Lemmas~\ref{lem:ak-to-pivot} and~\ref{lem:derived}(2) yields $\AK_n(a,b) \ac (D_n, T) \ac (D_n, b^{-1}) \ac (a,b)$.

(2) Let $\pi \colon G \twoheadrightarrow Q_n$ be the quotient map and put $L = \pi(\ncl{a}_G) \le Q_n$. By hypothesis $L$ is abelian, and since $\langle a,b \rangle = G$ we have $\langle A,B \rangle = Q_n$ and $L = \ncl{A}_{Q_n}$. Set $A_i = B^i A B^{-i} \in L$ for $i \in \Z$, and let $K = \langle A_i : i \in \Z \rangle \le L$. Conjugation by $B^{\pm 1}$ permutes the generators $\{A_i : i \in \Z\}$ and therefore normalizes $K$; since $A = A_0 \in K \le L$ and $L$ is abelian, conjugation by $A^{\pm 1}$ fixes $K$ elementwise. Because $\langle A,B \rangle = Q_n$, $K$ is normal in $Q_n$ and contains $A$, whence $L = K$.

For each $i \in \Z$, conjugating $B A^n B^{-1} = A^{n+1}$ by $B^i$ gives $B A_i^n B^{-1} = A_i^{n+1}$. Because $L$ is abelian, both $X \mapsto B X^n B^{-1}$ and $X \mapsto X^{n+1}$ are group endomorphisms of $L$; since they agree on the generating set $\{A_i : i \in \Z\}$ of $L$, every $X \in L$ satisfies $B X^n B^{-1} = X^{n+1}$. Taking $X = W = \pi(w) \in L$, left-multiplying $B W^n B^{-1} = W^{n+1}$ by $B^{-1}$ and right-multiplying by $W^{-n}$ yields
\[
  W^n B^{-1} W^{-n} = B^{-1} W^{n+1} W^{-n} = B^{-1} W \qquad \text{in } Q_n.
\]
Thus $b^{-1} w$ and $b^{-1}$ have conjugate images in $Q_n = G/\ncl{D_n(a,b)}_G$. Lemma~\ref{lem:derived}(2) and the second part of Lemma~\ref{lem:ak-to-pivot} give $(D_n, b^{-1} w) \ac (D_n, b^{-1}) \ac (a,b)$.

(3) At $n = 1$,~\eqref{eq:bs-transport} reads $B A B^{-1} = A^2$, so $A_{i+1} = B A_i B^{-1} = A_i^2 \in \langle A_i \rangle$ for every $i \in \Z$. Consequently $\langle A_{i+1} \rangle \subseteq \langle A_i \rangle$ for all $i \in \Z$, and the ascending union $K = \bigcup_{i \le 0} \langle A_i \rangle \le Q_1$ is a subgroup of $Q_1$ that is abelian (any two elements lie in a common cyclic subgroup $\langle A_i \rangle$), contains $A = A_0$, is centralized by $A$, and is normalized by $B^{\pm 1}$ (as $B \langle A_i \rangle B^{-1} = \langle A_{i+1} \rangle \subseteq \langle A_i \rangle$ and $B^{-1} \langle A_i \rangle B = \langle A_{i-1} \rangle \subseteq K$). Since $\langle A,B \rangle = Q_1$, $K$ is normal in $Q_1$, so $\pi(\ncl{a}_G) = \ncl{A}_{Q_1} = K$ is abelian and part~(2) applies.
\end{proof}

First, in $G = S_3$ generated by $a = (1\,2\,3)$ and $b = (1\,2)$, one has $b^{-1} a^2 b = a$, so $D_1(a,b) = 1$; dropping $w \in \ncl{a}_{S_3} = A_3$ by taking $w = b \notin A_3$ yields $(D_1(a,b), b^{-1} w) = (1,1)$, which is fixed by every ordinary move and cannot reach $(a,b)$. Second, in the simple group $G = A_5$ with $a = (1\,2\,3)$ ($a^3 = 1$) and $b = (1\,2)(4\,5)$, one still has $b^{-1} a^2 b = a$ and $D_1(a,b) = 1$, while $\langle a,b \rangle \cong S_3$ is a proper subgroup of $A_5$; because $\ncl{a}_{A_5} = A_5$, the element $w = b$ satisfies $w \in \ncl{a}_{A_5}$, yet dropping $\langle a,b \rangle = G$ again leaves $(D_1(a,b), b^{-1} w) = (1,1) \not\ac (a,b)$. Thus membership cannot simply be omitted from these partner criteria, and generation cannot be omitted from the index-one or torsion versions. The second example also loses abelianity of the image of the normal closure, so it leaves open the necessity of generation in Proposition~\ref{prop:commutator-criteria}(2).

\begin{lemma}\label{lem:pivot-torsion}
Let $G$ be a group, $a,b \in G$, and $n \in \Z$, and suppose the image $A$ of $a$ in $Q_n = G/\ncl{D_n(a,b)}_G$ has finite order $d \ge 1$. Then $\gcd(d,n) = \gcd(d,n+1) = 1$, conjugation by $B$ normalizes the cyclic subgroup $\langle A \rangle \le Q_n$, and:
\begin{enumerate}
\item $\AK_n(a,b) \ac (a,b)$ in $G^2$;
\item if $\langle a,b \rangle = G$ and $w \in \ncl{a}_G$, then $\bigl(D_n(a,b),\, b^{-1} w\bigr) \ac (a,b)$ in $G^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $B A^n B^{-1} = A^{n+1}$ in $Q_n$, the conjugate powers $A^n$ and $A^{n+1}$ have the same finite order:
\[
  \frac{d}{\gcd(d,|n|)} = \ord_{Q_n}(A^n) = \ord_{Q_n}(A^{n+1}) = \frac{d}{\gcd(d,|n+1|)}.
\]
Thus $g := \gcd(d,n) = \gcd(d,n+1)$ divides both $n$ and $n+1$, hence divides $(n+1) - n = 1$, so $g = 1$. Consequently both $A^n$ and $A^{n+1}$ generate $\langle A \rangle$, and
\[
  B \langle A \rangle B^{-1} = B \langle A^n \rangle B^{-1} = \langle B A^n B^{-1} \rangle = \langle A^{n+1} \rangle = \langle A \rangle.
\]
In particular $C = B A B^{-1} \in \langle A \rangle$ commutes with $A$, so Proposition~\ref{prop:commutator-criteria}(1) yields~(1). When $\langle a,b \rangle = G$, we have $\langle A,B \rangle = Q_n$, so $\langle A \rangle$ is normalized by both $A$ and $B$ and is therefore normal in $Q_n$. Hence $\ncl{A}_{Q_n} = \langle A \rangle$ is cyclic and abelian, and Proposition~\ref{prop:commutator-criteria}(2) yields~(2).
\end{proof}

\begin{lemma}\label{lem:height-torsion}
Let $G$ be a group, $a,b \in G$, and $n \in \Z$. If there exists $r \in F(x,y)$ with $\varepsilon_y(r) \neq 0$ and $r(a,b) = 1$ in $G$, then the image $A$ of $a$ in $Q_n = G/\ncl{D_n(a,b)}_G$ has finite order. Specifically, $A = 1$ when $n \in \{0,-1\}$, and $\ord_{Q_n}(A)$ divides $\bigl|(n+1)^{|\varepsilon_y(r)|} - n^{|\varepsilon_y(r)|}\bigr|$ when $n \notin \{0,-1\}$.
\end{lemma}

\begin{proof}
At $n = 0$,~\eqref{eq:bs-transport} gives $A^1 = B A^0 B^{-1} = 1$, and at $n = -1$ it gives $1 = A^0 = B A^{-1} B^{-1}$ so $A = 1$. Assume now that $n \notin \{0,-1\}$. Represent $r$ by any spelling in $\{x^{\pm 1}, y^{\pm 1}\}^*$, and let $u \ge 0$ and $d \ge 0$ count its occurrences of $y$ and $y^{-1}$, respectively, so that $\varepsilon_y(r) = u - d \neq 0$ and $h := |u - d| \ge 1$. Group maximal runs of $x^{\pm 1}$ to write
\[
  r(x,y) = x^{e_0} \prod_{l=1}^{u+d} \bigl(y^{\eta_l} x^{e_l}\bigr) \qquad (\eta_l \in \{+1,-1\},\ e_l \in \Z).
\]
We move the initial power $A^{n^d (n+1)^u}$ from left to right across $r(A,B)$ in $Q_n$:
\begin{equation}\label{eq:word-transport}
  A^{n^d (n+1)^u}\, r(A,B) = r(A,B)\, A^{n^u (n+1)^d}.
\end{equation}
Indeed, powers of $A$ commute with every factor $A^{e_l}$. After crossing $i$ positive letters $B$ ($0 \le i \le u$) and $j$ negative letters $B^{-1}$ ($0 \le j \le d$), the running exponent of $A$ is $E_{i,j} = n^{d - j + i}(n+1)^{u - i + j}$. Since $i \le u$ and $j \le d$, both exponents $d - j + i \ge 0$ and $u - i + j \ge 0$ remain nonnegative: if the next $B^{\pm 1}$ letter has $\eta = +1$, then $i < u$ so $u - i + j \ge 1$ and $A^{E_{i,j}} B = B A^{E_{i+1,j}}$ by $A^{n+1} B = B A^n$; if $\eta = -1$, then $j < d$ so $d - j + i \ge 1$ and $A^{E_{i,j}} B^{-1} = B^{-1} A^{E_{i,j+1}}$ by $A^n B^{-1} = B^{-1} A^{n+1}$. Notice that~\eqref{eq:word-transport} holds for \emph{every} $n \in \Z$ without division.

Because $r(a,b) = 1$ in $G$, we have $r(A,B) = 1$ in $Q_n$, so~\eqref{eq:word-transport} simplifies to $A^{n^d (n+1)^u} = A^{n^u (n+1)^d}$, i.e., $A^\Delta = 1$ where $\Delta = n^d (n+1)^u - n^u (n+1)^d$. Putting $m = \min(u,d)$, we factor
\[
  |\Delta| = |n|^m |n+1|^m \bigl|(n+1)^h - n^h\bigr|.
\]
Because $n \notin \{0,-1\}$, the consecutive integers $n$ and $n+1$ are nonzero and have opposite parities, so $|n| \neq |n+1|$ and $(n+1)^h \neq n^h$ for every $h \ge 1$ (even when $h$ is even, $|n+1|^h \neq |n|^h$). Hence $\Delta \neq 0$ and $A$ has finite order $\delta = \ord_{Q_n}(A) \ge 1$ dividing $|\Delta|$. By Lemma~\ref{lem:pivot-torsion}, $\gcd(\delta,n) = \gcd(\delta,n+1) = 1$; hence $\delta$ is coprime to $|n|^m |n+1|^m$ and therefore divides $\bigl|(n+1)^h - n^h\bigr|$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:relation-ak}--\ref{thm:single-pivot} and Corollary~\ref{cor:finite-order}]
Part~(1) of Theorem~\ref{thm:single-pivot} is Lemma~\ref{lem:height-torsion}; part~(2) is Proposition~\ref{prop:commutator-criteria}(1)--(2); and part~(3) combines Lemma~\ref{lem:pivot-torsion} (observing that $a^N = 1$ in $G$ implies $A^N = 1$ in $Q_n$) with Proposition~\ref{prop:commutator-criteria}(3).

For Theorem~\ref{thm:relation-ak}, suppose $r \in F(x,y)$ satisfies $r(a,b) = 1$ in $G$ with $(\varepsilon_x(r),\varepsilon_y(r)) \neq (0,0)$. If $\varepsilon_y(r) \neq 0$, then Lemma~\ref{lem:height-torsion} and Lemma~\ref{lem:pivot-torsion}(1) yield $\AK_n(a,b) \ac (a,b)$. If instead $\varepsilon_x(r) \neq 0$, let $\tilde{r}(x,y) = r(y,x) \in F(x,y)$; then $\varepsilon_y(\tilde{r}) = \varepsilon_x(r) \neq 0$ and $\tilde{r}(b,a) = r(a,b) = 1$ in $G$. Applying the first case to $(b,a)$ at index $-(n+1) \in \Z$ gives $\AK_{-(n+1)}(b,a) \ac (b,a)$, and composing with Lemma~\ref{lem:derived}(3) and the eight-move swap of Lemma~\ref{lem:derived}(1) yields
\[
  \AK_n(a,b) \ac \AK_{-(n+1)}(b,a) \ac (b,a) \ac (a,b),
\]
proving~\eqref{eq:ak-reaches-ab}.

To establish the abelianization equivalence, let $H = \langle a,b \rangle \le G$ and consider the surjective homomorphism $\mathrm{ev}_{a,b} \colon F(x,y) \twoheadrightarrow H$ with kernel $K = \ker(\mathrm{ev}_{a,b})$. Since $[F(x,y),F(x,y)] = \ker\bigl((\varepsilon_x,\varepsilon_y) \colon F(x,y) \twoheadrightarrow \Z^2\bigr)$ and $\mathrm{ev}_{a,b}([F(x,y),F(x,y)]) = [H,H]$, the induced abelianization isomorphism is
\[
  H_{\ab} = H/[H,H] \cong F(x,y)/\bigl(K \cdot [F(x,y),F(x,y)]\bigr) \cong \Z^2 / (\varepsilon_x,\varepsilon_y)(K).
\]
There exists $r \in K$ with $(\varepsilon_x(r),\varepsilon_y(r)) \neq (0,0)$ if and only if the lattice subgroup $\Lambda := (\varepsilon_x,\varepsilon_y)(K) \le \Z^2$ is nonzero, which holds if and only if $\rk_{\Q}(H_{\ab} \otimes_{\Z} \Q) = 2 - \rk_{\Z}(\Lambda) < 2$.

For the uniform word-program assertion, fix $n \in \Z$ and a word $r \in F(x,y)$ with $(\varepsilon_x(r),\varepsilon_y(r)) \neq (0,0)$, and put $U_r = F(x,y)/\ncl{r}_{F(x,y)}$ with generator images $\bar{x},\bar{y} \in U_r$. Because $r(\bar{x},\bar{y}) = 1$ in $U_r$,~\eqref{eq:ak-reaches-ab} furnishes a finite sequence of ordinary moves in $U_r^2$ from $\AK_n(\bar{x},\bar{y})$ to $(\bar{x},\bar{y})$. Choose a word $w_t \in F(x,y)$ lifting each conjugator used in that finite path. For any group $G$ and any $(a,b) \in G^2$ satisfying $r(a,b) = 1$, $\mathrm{ev}_{a,b}$ factors through a homomorphism $\bar{\varphi} \colon U_r \to G$ sending $(\bar{x},\bar{y}) \mapsto (a,b)$ and lifting conjugators to $w_t(a,b)$, so applying $\bar{\varphi}$ entrywise to the $U_r^2$-path yields a valid ordinary path in $G^2$ from $\AK_n(a,b)$ to $(a,b)$ using the fixed instruction list.

Finally, Corollary~\ref{cor:finite-order} follows by taking $r = x^N$ ($\varepsilon_x(r) = N \ge 1$) or $r = y^N$ ($\varepsilon_y(r) = N \ge 1$); for $\langle a,b \mid a^2 = b^3 \rangle$, take $r = x^2 y^{-3}$ with $(\varepsilon_x(r),\varepsilon_y(r)) = (2,-3) \neq (0,0)$, observing that $a \mapsto 3, b \mapsto 2$ in $\Z$ witnesses infinite order of both generators while $a \mapsto (1\,2), b \mapsto (1\,2\,3)$ in $S_3$ witnesses noncommutativity.
\end{proof}

\begin{remark}\label{rem:two-row-vacuity}
Two boundary points clarify Theorem~\ref{thm:single-pivot}:
\begin{enumerate}
\item \emph{Vacuity of two-row torsion.} In any group $G$ and for any $n \in \Z$, killing \emph{both} rows of $\AK_n(a,b)$ forces the images $\tilde{a},\tilde{b}$ of $a,b$ in $G/\ncl{P_n(a,b),T(a,b)}_G$ to equal~$1$: indeed $\tilde{a}\tilde{b}\tilde{a} = \tilde{b}\tilde{a}\tilde{b}$ implies $(\tilde{a}\tilde{b})\tilde{a}(\tilde{a}\tilde{b})^{-1} = \tilde{b}$, while $\tilde{a}^n = \tilde{b}^{n+1}$ commutes with both $\tilde{a}$ and $\tilde{b}$, so conjugating $\tilde{a}^n = \tilde{b}^{n+1}$ by $\tilde{a}\tilde{b}$ gives $\tilde{b}^n = \tilde{b}^{n+1}$, hence $\tilde{b} = 1$ and $\tilde{a} = (\tilde{a}\tilde{b})^{-1}\tilde{b}(\tilde{a}\tilde{b}) = 1$. Thus finite order in the two-row quotient holds universally (including for $\AK(3)$ in $F_2$) and carries no move information; all content of Theorem~\ref{thm:single-pivot}(3) lies in using the \emph{one-row} quotient $Q_n = G/\ncl{D_n(a,b)}_G$.
\item \emph{Residual finiteness of $Q_n$ versus $G$.} Whenever $Q_n = G/\ncl{D_n(a,b)}_G$ is residually finite, every finite quotient $\bar{Q}$ of $Q_n$ assigns finite order to the image of $A$, so Lemma~\ref{lem:pivot-torsion} forces $[A,C]$ into the kernel of $Q_n \twoheadrightarrow \bar{Q}$; intersecting over all finite quotients gives $[A,C] = 1$ in $Q_n$ and hence $\AK_n(a,b) \ac (a,b)$ by Proposition~\ref{prop:commutator-criteria}(1). For comparison, $F_2$ is residually finite. Along the path spelling a nonempty reduced word, each generator defines a partial bijection on the distinct prefix vertices (use a right action). Extend each to a permutation of these vertices to separate the endpoints. Yet $F_2/\ncl{D_3}_{F_2}$ fails residual finiteness by Proposition~\ref{prop:residual} and the finite-quotient argument just given. It is even non-Hopfian in the sense of~\cite{BS1962}. The substitution $A\mapsto A^3$, $B\mapsto B$ preserves the defining relation, has $A^4=BA^3B^{-1}$ in its image and hence is onto, but kills $[A,C]\ne1$ since $C^3=A^4$.
\end{enumerate}
\end{remark}

\section{Fixed-Pivot Residue Calculus, Bounded Representatives, and Index-Three Obstructions}\label{sec:forms}

We next analyze ordinary reductions that keep the pivot row $D_n(a,b)$ (or a torus row $a^m b^{-n}$) unchanged at both endpoints, matching the remaining Lean targets in \lean{Frontier.BSPivot} and \lean{Frontier.PivotForms}.

\begin{lemma}\label{lem:crossing-residue}
Let $G$ be a group, $a,b \in G$, and $n \in \Z$.
\begin{enumerate}
\item \emph{Crossing (\lean{crossing}).} For all $u,v \in G$ and every $t \in \Z$,
\begin{align*}
  \bigl(u a^{(n+1)t} b v,\, D_n\bigr) &\ac \bigl(u b a^{nt} v,\, D_n\bigr),\\
  \bigl(u a^{nt} b^{-1} v,\, D_n\bigr) &\ac \bigl(u b^{-1} a^{(n+1)t} v,\, D_n\bigr).
\end{align*}
\item \emph{Three-exponent residues (\lean{residue}).} For all $p,q,k,p',q',k' \in \Z$, if $(n+1) \mid (p'-p)$ and $n \mid (q'-q)$, then
\[
  \bigl(B(p,q,k),\, D_n\bigr) \ac \bigl(B(p',q',k'),\, D_n\bigr) \qquad \text{in } G^2.
\]
\item \emph{Double Baumslag--Solitar form (\lean{twoCycle}).} For every $n \in \Z$,
\[
  \AK_n(a,b) \ac \bigl(B(-(2n+1),\, 2n+1,\, 0),\, D_n\bigr) \qquad \text{in } G^2.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Work in $Q_n = G/\ncl{D_n(a,b)}_G$ with generator images $A,B$ satisfying~\eqref{eq:bs-transport}. For~(1), raising the conjugacy identities $A^{n+1}=B A^n B^{-1}$ and $A^n=B^{-1} A^{n+1} B$ to the integer power $t \in \Z$ gives $U A^{(n+1)t} B V = U B A^{nt} V$ and $U A^{nt} B^{-1} V = U B^{-1} A^{(n+1)t} V$ in $Q_n$, so Lemma~\ref{lem:derived}(2) gives both equivalences.

For~(2), notice first that for any $p_0,q_0,k_0,t \in \Z$, conjugating $B(p_0,q_0,k_0) = A^{p_0} B A^{q_0} B^{-1} A^{k_0} B^{-1}$ in $Q_n$ by $A^{(n+1)t}$ and applying $A^{(n+1)t} B = B A^{nt}$, $B^{-1} A^{-(n+1)t} = A^{-nt} B^{-1}$, and $A^{nt} B^{-1} = B^{-1} A^{(n+1)t}$ yields
\begin{align*}
  A^{(n+1)t} B(p_0,q_0,k_0) A^{-(n+1)t}
  &= A^{p_0}\bigl(A^{(n+1)t} B\bigr) A^{q_0} B^{-1} A^{k_0}\bigl(B^{-1} A^{-(n+1)t}\bigr)\\
  &= A^{p_0} B A^{q_0}\bigl(A^{nt} B^{-1}\bigr) A^{k_0 - nt} B^{-1}\\
  &= B(p_0, q_0, k_0 + t).
\end{align*}
Hence the third exponent may be shifted by any integer $t \in \Z$ up to conjugacy in $Q_n$ (valid even when $n \in \{0,-1\}$, with no division). Next, write $p' - p = (n+1)s$ and $q' - q = nr$ with $s,r \in \Z$. In $Q_n$,
\begin{align*}
  B(p',q',k) &= A^p\bigl(A^{(n+1)s} B\bigr) A^{q + nr} B^{-1} A^k B^{-1}\\
             &= A^p B A^q \bigl(A^{n(r+s)} B^{-1}\bigr) A^k B^{-1}\\
             &= B\bigl(p, q, k + (n+1)(r+s)\bigr),
\end{align*}
which is conjugate in $Q_n$ to $B(p,q,k)$ by the third-slot shift with $t = -(n+1)(r+s)$, and likewise $B(p',q',k)$ is conjugate in $Q_n$ to $B(p',q',k')$ with $t = k' - k$. Lemma~\ref{lem:derived}(2) gives~(2).

For~(3), Lemmas~\ref{lem:ak-to-pivot} and~\ref{lem:derived}(1) give $\AK_n(a,b) \ac (D_n,T) \ac (T,D_n) = (B(1,1,-1),D_n)$, and applying~(2) with $p'-1 = -2(n+1)$, $q'-1 = 2n$, and $k' = 0$ finishes the proof.
\end{proof}

Notice that in Lemma~\ref{lem:crossing-residue}(2) at $n = 0$ or $n = -1$, divisibility by $0$ means equality ($0 \mid \Delta \Leftrightarrow \Delta = 0$), fixing $q' = q$ at $n = 0$ and $p' = p$ at $n = -1$.

\begin{proposition}\label{prop:small-and-ak3}
\begin{enumerate}
\item \emph{Indices one and two (\lean{smallPivots}).} For every group $G$, all $a,b \in G$, and all $p,q,k \in \Z$, both $\bigl(B(p,q,k),\, D_1\bigr) \ac (a,b)$ and $\bigl(B(p,q,k),\, D_2\bigr) \ac (a,b)$ hold in $G^2$.
\item \emph{Index three in $F_2$ (\lean{onlyAK3}).} In $F_2 = F(x,y)$, let $\bar{p} = p \bmod 4 \in \{0,1,2,3\}$ and $\bar{q} = q \bmod 3 \in \{0,1,2\}$. For all $p,q,k \in \Z$, $\bigl(B(p,q,k; x,y),\, D_3(x,y)\bigr) \ac (x,y)$ holds whenever $(\bar{p},\bar{q}) \notin \{(1,1),(3,2)\}$, and when $(\bar{p},\bar{q}) \in \{(1,1),(3,2)\}$ one has
\[
  \bigl(B(p,q,k; x,y),\, D_3(x,y)\bigr) \ac (x,y) \iff \AK(3) \ac (x,y).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Let $G$ be any group, $a,b \in G$, and $n \in \Z$. We first establish two general reduction cases for $(B(p,q,k),D_n)$ in $G^2$:
\begin{itemize}
\item \emph{Divisible slot.} If $n \mid q$, Lemma~\ref{lem:crossing-residue}(2) gives $(B(p,q,k),D_n) \ac (B(p,0,-p),D_n)$, and $B(p,0,-p) = a^p b b^{-1} a^{-p} b^{-1} = b^{-1}$. If $(n+1) \mid p$, Lemma~\ref{lem:crossing-residue}(2) gives $(B(p,q,k),D_n) \ac (B(0,q,-q),D_n)$, and $B(0,q,-q) = b a^q b^{-1} a^{-q} b^{-1} = (b a^q) b^{-1} (b a^q)^{-1}$, which conjugates to $b^{-1}$. In either case $(B(p,q,k),D_n) \ac (b^{-1},D_n) \ac (D_n,b^{-1}) \ac (a,b)$ by Lemmas~\ref{lem:derived}(1) and~\ref{lem:ak-to-pivot}.
\item \emph{Divisor representative.} In the free group compare the stronger signed divisibility range in \cite{Softspace}, theorem \lean{family\_30\_divisor\_all}. In its notation, substituting $x=b^{-1},y=a$ takes the first relator to $bD_nb^{-1}$ and the inverse of the second to $B(m,-m,-k)$. Evaluating a free path and reordering and inverting the basis gives the corresponding ambient result. We include the direct argument for the range needed here. Suppose $n \ge 1$ and $(p,q)$ is congruent modulo $(n+1,n)$ to $(e,-e)$ for some nonzero integer $e$ dividing $n+1$. By Lemma~\ref{lem:crossing-residue}(2), $(B(p,q,k),D_n) \ac (U_e,D_n)$ where $U_e = B(e,-e,0) = a^e b a^{-e} b^{-2}$. In $G/\ncl{U_e}_G$, the generator images $\tilde{a},\tilde{b}$ satisfy $\tilde{a}^e \tilde{b} \tilde{a}^{-e} = \tilde{b}^2$ and hence by induction $\tilde{a}^{ei}\tilde{b}^{\pm 1}\tilde{a}^{-ei} = \tilde{b}^{\pm 2^i}$ for every integer $i \ge 0$. If $n+1 = ei$ with $i \ge 1$ ($e > 0$), then
\[
  D_n(\tilde{a},\tilde{b}) = \tilde{a}^{-1}\bigl(\tilde{a}^{ei}\tilde{b}^{-1}\tilde{a}^{-ei}\bigr)\tilde{b} = \tilde{a}^{-1}\tilde{b}^{1 - 2^i}
\]
in $G/\ncl{U_e}_G$. If instead $-(n+1) = ei$ with $i \ge 1$ ($e < 0$), conjugating $D_n(\tilde{a},\tilde{b})$ by $\tilde{a}^{-n-1}$ gives
\[
  \tilde{a}^{-n-1} D_n(\tilde{a},\tilde{b}) \tilde{a}^{n+1} = \tilde{a}^{-1}\tilde{b}^{-1}\bigl(\tilde{a}^{ei}\tilde{b}\tilde{a}^{-ei}\bigr) = \tilde{a}^{-1}\tilde{b}^{2^i - 1}.
\]
In both cases $D_n(a,b)$ is conjugate modulo $\ncl{U_e}_G$ to $a^{-1} b^m$ (with $m = 1 - 2^i$ or $m = 2^i - 1$), so $(U_e,D_n) \ac (U_e, a^{-1} b^m)$ by Lemma~\ref{lem:derived}(2). Now modulo $\ncl{a^{-1} b^m}_G$ the image of $a$ equals the image of $b^m$, which commutes with $b$, so $U_e = a^e b a^{-e} b^{-2}$ maps to $b^{-1}$. Applying Lemma~\ref{lem:derived}(2) again gives
\[
  (U_e, a^{-1} b^m) \ac (b^{-1}, a^{-1} b^m) \ac (b^{-1}, a^{-1}) \ac (a,b).
\]
\end{itemize}

For~(1), at $n = 1$ every $q \in \Z$ satisfies $1 \mid q$, so the divisible-slot case covers all $(p,q,k)$. At $n = 2$, the moduli are $(3,2)$; any pair with $3 \nmid p$ and $2 \nmid q$ has $(p \bmod 3, q \bmod 2) \in \{(1,1),(2,1)\}$, represented by $(e,-e)$ for $e = 1$ and $e = -1$ respectively, both of which divide $n+1 = 3$. Hence the divisor-representative case covers all remaining triples in every group $G$.

For~(2), take $G = F_2 = F(x,y)$ and $n = 3$, with moduli $(4,3)$. Of the twelve residue pairs $(\bar{p},\bar{q}) \in \{0,1,2,3\} \times \{0,1,2\}$, six satisfy $\bar{p} = 0$ or $\bar{q} = 0$ and reduce by the divisible-slot case. Four of the remaining six nonzero pairs are represented by $(e,-e) \bmod (4,3)$ with $e \mid 4$: namely $e = 1 \mapsto (1,2)$, $e = -1 \mapsto (3,1)$, $e = 2 \mapsto (2,1)$, and $e = -2 \mapsto (2,2)$, all of which reduce to $(x,y)$ by the divisor-representative case.

Only $(\bar{p},\bar{q}) = (1,1)$ and $(\bar{p},\bar{q}) = (3,2)$ remain. When $(\bar{p},\bar{q}) = (1,1)$, Lemma~\ref{lem:crossing-residue}(2) and Lemma~\ref{lem:ak-to-pivot} give $(B(p,q,k),D_3) \ac (B(1,1,-1),D_3) = (T,D_3) \ac (D_3,T) \ac \AK(3)$, so reachability to $(x,y)$ is equivalent to $\AK(3) \ac (x,y)$. When $(\bar{p},\bar{q}) = (3,2)$, Lemma~\ref{lem:crossing-residue}(2) gives $(B(p,q,k),D_3) \ac (B(-1,-1,1),D_3)$. Let $\iota \in \Aut(F_2)$ be the involution $\iota(x) = x^{-1}$, $\iota(y) = y$. Because $\iota$ is a group automorphism of $F_2$, applying $\iota$ entrywise and to every conjugator transports ordinary move sequences in $F_2^2$ bijectively: $R \ac S \Leftrightarrow \iota(R) \ac \iota(S)$. Direct calculation gives $\iota(B(-1,-1,1)) = B(1,1,-1) = T$ and $\iota(D_3) = x^{-3} y^{-1} x^4 y = x^{-3} D_3^{-1} x^3$, while $\iota(x,y) = (x^{-1},y) \ac (x,y)$ by one inversion. Since $(T, x^{-3} D_3^{-1} x^3) \ac (T, D_3) \ac \AK(3)$, we obtain
\begin{align*}
  \bigl(B(-1,-1,1), D_3\bigr) \ac (x,y)
  &\iff \bigl(T, x^{-3} D_3^{-1} x^3\bigr) \ac (x^{-1},y)\\
  &\iff \AK(3) \ac (x,y),
\end{align*}
completing the proof of~(2).
\end{proof}

\begin{proposition}\label{prop:residual}
In $F_2 = F(x,y)$:
\begin{enumerate}
\item No nonempty reduced word evaluates to $1$ on $(x,y)$, and the image of $x$ in $F_2/\ncl{D_3(x,y)}_{F_2}$ has infinite order.
\item One has $\kappa(x,y) = [x, y x y^{-1}] \notin \ncl{D_3(x,y)}_{F_2}$ (\lean{residual}).
\end{enumerate}
Consequently, on the free basis $(x,y)$ at index $n = 3$, the ambient exponent-relation test of Theorem~\ref{thm:relation-ak}, the single-pivot torsion test of Theorem~\ref{thm:single-pivot}\textup{(3)}, the single-commutator test of Theorem~\ref{thm:single-pivot}\textup{(2)(a)}, and---because $x, y x y^{-1} \in \ncl{x}_{F_2}$---the abelian-normal-closure test of Theorem~\ref{thm:single-pivot}\textup{(2)(b)} all fail. None of these failed sufficient tests decides whether $\AK(3) \ac (x,y)$ holds in $F_2^2$.
\end{proposition}

\begin{proof}
For~(1), freeness of $F_2$ on $(x,y)$ precludes any nontrivial relation $r(x,y) = 1$. Define $\psi \colon F_2 \to \Sym(\Q)$ by $\psi(x)(z) = z + 1$ and $\psi(y)(z) = \frac{4}{3}z$ for $z \in \Q$. For every $z \in \Q$,
\[
  \bigl(\psi(y)\psi(x)^3\psi(y)^{-1}\bigr)(z) = \frac{4}{3}\Bigl(\frac{3}{4}z + 3\Bigr) = z + 4 = \psi(x)^4(z),
\]
so $\psi(D_3(x,y)) = \mathrm{id}_{\Q}$ and $\psi$ factors through $F_2/\ncl{D_3(x,y)}_{F_2}$, where $\psi(x)^m(0) = m \neq 0$ for all $m \in \Z \setminus \{0\}$.

For~(2), set $\Omega = \Z \times \N$ (with $0 \in \N$) and define $\alpha \colon \Omega \to \Omega$ by $\alpha(i,k) = (i+1,k)$, which is a bijection with $\alpha^{-1}(i,k) = (i-1,k)$. To define $\beta \colon \Omega \to \Omega$, given $(i,k) \in \Z \times \N$, divide $i$ by $3$ with remainder $r \in \{0,1,2\}$, writing $i = 3q + r$ ($q \in \Z$); since $3k + r \ge 0$, divide $3k + r$ by $4$ with remainder $s \in \{0,1,2,3\}$, writing $3k + r = 4l + s$ ($l \in \N$), and put $\beta(i,k) = (4q + s, l)$. Conversely, given $(j,l) \in \Z \times \N$, dividing $j = 4q + s$ ($q \in \Z$, $s \in \{0,1,2,3\}$) and then $4l + s = 3k + r$ ($k \in \N$, $r \in \{0,1,2\}$) uniquely recovers $(i,k) = (3q + r, k)$, so $\beta \in \Sym(\Omega)$ with $\beta^{-1}(4q + s, l) = (3q + r, k)$.

For any $(i,k) = (3q + r, k) \in \Omega$, we have $\alpha^3(i,k) = (3(q+1) + r, k)$ with the same remainder $r$ and hence the same $(l,s)$ in $3k + r = 4l + s$, so
\[
  \beta\bigl(\alpha^3(i,k)\bigr) = \bigl(4(q+1) + s,\, l\bigr) = \alpha^4(4q + s, l) = \alpha^4\bigl(\beta(i,k)\bigr).
\]
Thus $\beta \alpha^3 \beta^{-1} = \alpha^4$, which means the homomorphism $\rho \colon F_2 \to \Sym(\Omega)$ sending $(x,y) \mapsto (\alpha,\beta)$ satisfies $\rho(D_3(x,y)) = \mathrm{id}_{\Omega}$ and $\ncl{D_3(x,y)}_{F_2} \subseteq \ker\rho$. Put $\gamma = \beta \alpha \beta^{-1} = \rho(y x y^{-1})$. Evaluating $\alpha\gamma$ and $\gamma\alpha$ at $(2,0) \in \Omega$:
\begin{itemize}
\item From $2 = 4 \cdot 0 + 2$ and $4 \cdot 0 + 2 = 3 \cdot 0 + 2$, we get $\beta^{-1}(2,0) = (2,0)$, then $\alpha(2,0) = (3,0)$; from $3 = 3 \cdot 1 + 0$ and $3 \cdot 0 + 0 = 4 \cdot 0 + 0$, we get $\beta(3,0) = (4,0)$, so $\gamma(2,0) = (4,0)$ and $(\alpha\gamma)(2,0) = (5,0)$.
\item Conversely, $\alpha(2,0) = (3,0)$; from $3 = 4 \cdot 0 + 3$ and $4 \cdot 0 + 3 = 3 \cdot 1 + 0$, we get $\beta^{-1}(3,0) = (0,1)$, then $\alpha(0,1) = (1,1)$; from $1 = 3 \cdot 0 + 1$ and $3 \cdot 1 + 1 = 4 \cdot 1 + 0$, we get $\beta(1,1) = (0,1)$, so $(\gamma\alpha)(2,0) = (0,1) \neq (5,0)$.
\end{itemize}
Therefore $\rho(\kappa(x,y)) = [\alpha,\gamma] \neq \mathrm{id}_{\Omega}$, whence $\kappa(x,y) \notin \ncl{D_3(x,y)}_{F_2}$. Because $x \in \ncl{x}_{F_2}$ and $y x y^{-1} \in \ncl{x}_{F_2}$, this single element witnesses noncommutativity of the image of $\ncl{x}_{F_2}$ in $F_2/\ncl{D_3(x,y)}_{F_2}$ as well as failure of the premise of Proposition~\ref{prop:commutator-criteria}(1). Both criteria in Theorem~\ref{thm:single-pivot}(2) and the criterion in Theorem~\ref{thm:relation-ak} give only sufficient conditions; an ordinary path from $\AK(3)$ to $(x,y)$ in $F_2^2$ is free to modify both rows rather than keeping $D_3(x,y)$ intact.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:index-three}]
Combine Lemma~\ref{lem:crossing-residue}(2)--(3), Proposition~\ref{prop:small-and-ak3}, and Proposition~\ref{prop:residual}.
\end{proof}

We finish the qualitative theory by recording the general fixed-pattern and torus-pivot bounded-representative propositions corresponding to \lean{Frontier.PivotForms}. For a list $l = [(e_1,\beta_1),\dots,(e_m,\beta_m)]$ of pairs $(e_i,\beta_i) \in \Z \times \{\mathtt{true},\mathtt{false}\}$, write $\sigma(\mathtt{true}) = +1$, $\sigma(\mathtt{false}) = -1$, set
\[
  \mathrm{letters}(a,b,l) = \prod_{i=1}^m a^{e_i} b^{\sigma(\beta_i)} \in G
\]
(empty product equal to $1$), and let $\mathrm{ups}(l)$ and $\mathrm{downs}(l)$ count the positions with $\beta_i = \mathtt{true}$ and $\beta_i = \mathtt{false}$, respectively. Similarly, for a list $l = [(e_1,f_1),\dots,(e_k,f_k)]$ of integer pairs $(e_i,f_i) \in \Z^2$, set $\mathrm{syllables}(a,b,l) = \prod_{i=1}^k a^{e_i} b^{f_i} \in G$.

\begin{proposition}\label{prop:pattern-finite}
\begin{enumerate}
\item \emph{Pattern residues (\lean{patternResidue}).} Let $G$ be a group, $a,b \in G$, $n \in \Z$, and $l = [(e_1,\beta_1),\dots,(e_m,\beta_m)]$, $l' = [(e'_1,\beta'_1),\dots,(e'_m,\beta'_m)]$ two equal-length lists with $u = \mathrm{ups}(l)$ and $\mathrm{downs}(l) = u + 1$. If $\beta_i = \beta'_i$ and $(n(n+1))^u \mid (e'_i - e_i)$ for every $1 \le i \le m$, then
\[
  \bigl(\mathrm{letters}(a,b,l),\, D_n(a,b)\bigr) \ac \bigl(\mathrm{letters}(a,b,l'),\, D_n(a,b)\bigr) \qquad \text{in } G^2.
\]
\item \emph{Finite Miller--Schupp list at bounded input length (\lean{miller\allowbreak Schupp\allowbreak Finite}).} For every integer $n \ge 1$ and every $r \in F_2 = F(x,y)$ with $\varepsilon_y(r) = -1$, there exists a list $l$ of pairs in $\Z \times \{\mathtt{true},\mathtt{false}\}$ of length at most $|r|_{\mathrm{red}}$ (the freely reduced word length of $r$) with $u = \mathrm{ups}(l)$, $\mathrm{downs}(l) = u + 1$, and $0 \le e < (n(n+1))^u$ for every $(e,\beta) \in l$, such that
\[
  \bigl(D_n(x,y),\, r\bigr) \ac \bigl(D_n(x,y),\, \mathrm{letters}(x,y,l)\bigr) \qquad \text{in } F_2^2.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), put $M = (n(n+1))^u \in \Z$ and pass to $Q_n = G/\ncl{D_n(a,b)}_G$ with generator images $A,B$. It suffices by induction across positions $1 \le i \le m$ to verify that changing a single exponent $e_i$ to $e'_i = e_i - M t$ ($t \in \Z$) preserves conjugacy of $\mathrm{letters}(A,B,l)$ in $Q_n$. Factor $W = \mathrm{letters}(A,B,l) = U_1 (A^{e_i} V_1)$ right before $A^{e_i}$, so $U_1^{-1} W U_1 = A^{e_i} \widetilde{W}$ where $\widetilde{W} = V_1 U_1$ contains all $u$ occurrences of $B$ and all $u + 1$ occurrences of $B^{-1}$. Using this spelling with $d=u+1$ in~\eqref{eq:word-transport} and taking $t$-th powers in the resulting conjugacy $A^{nM}=\widetilde W A^{(n+1)M}\widetilde W^{-1}$ gives $A^{n M t} \widetilde{W} = \widetilde{W} A^{(n+1) M t}$ in $Q_n$ for every $n \in \Z$. Conjugating $A^{e_i} \widetilde{W}$ on the left by $A^{-(n+1) M t}$ therefore yields
\[
  A^{-(n+1) M t}\bigl(A^{e_i} \widetilde{W}\bigr)A^{(n+1) M t} = A^{e_i - (n+1) M t}\bigl(A^{n M t} \widetilde{W}\bigr) = A^{e_i - M t} \widetilde{W},
\]
and conjugating back by $U_1$ recovers $\mathrm{letters}(A,B,l)$ with $e_i$ replaced by $e_i - M t$. Lemma~\ref{lem:derived}(2) proves~(1). (Note that at $n \in \{0,-1\}$, if $u > 0$ then $M = 0$ forces $e'_i = e_i$, while if $u = 0$ then $M = 0^0 = 1$ and $A = 1$ in $Q_n$.)

For~(2), let $w$ be the freely reduced word of $r \in F_2$ of length $L_0 = |r|_{\mathrm{red}}$, and group maximal runs of $x^{\pm 1}$ before each occurrence of $y^{\pm 1}$ to write $r = \bigl(\prod_{i=1}^m x^{e_i} y^{\sigma(\beta_i)}\bigr) x^{e_{m+1}}$. Here $m \le L_0$, and $\varepsilon_y(r) = -1$ gives $u = \mathrm{ups}(l_0)$ and $\mathrm{downs}(l_0) = u + 1$ for $l_0 = [(e_1 + e_{m+1}, \beta_1),\allowbreak (e_2, \beta_2),\allowbreak \dots,\allowbreak (e_m, \beta_m)]$ (so $m = 2u + 1 \ge 1$). Conjugating row~$2$ of $(D_n(x,y), r)$ by $x^{e_{m+1}}$ produces $(D_n(x,y), \mathrm{letters}(x,y,l_0))$. Since $n \ge 1$, the modulus $M = (n(n+1))^u \ge 1$ is positive; replacing each $x$-exponent in $l_0$ by its least nonnegative remainder in $[0, M)$ defines $l$, and applying Lemma~\ref{lem:derived}(1), part~(1), and Lemma~\ref{lem:derived}(1) again yields $(D_n(x,y), r) \ac (D_n(x,y), \mathrm{letters}(x,y,l))$.
\end{proof}

\begin{proposition}\label{prop:torus-finite}
\begin{enumerate}
\item \emph{Torus-pivot residues (\lean{torusResidue}).} Let $G$ be a group, $a,b \in G$, $m,n \in \Z \setminus \{0\}$, and $l = [(e_1,f_1),\dots,(e_k,f_k)]$, $l' = [(e'_1,f'_1),\dots,(e'_k,f'_k)]$ two lists of the same length $k \ge 0$. If $m \mid (e'_i - e_i)$ and $n \mid (f'_i - f_i)$ for every $1 \le i \le k$, and
\begin{equation}\label{eq:torus-weight}
  n \sum_{i=1}^k e_i + m \sum_{i=1}^k f_i = n \sum_{i=1}^k e'_i + m \sum_{i=1}^k f'_i,
\end{equation}
then $\bigl(\mathrm{syllables}(a,b,l),\, a^m b^{-n}\bigr) \ac \bigl(\mathrm{syllables}(a,b,l'),\, a^m b^{-n}\bigr)$ in $G^2$.
\item \emph{Finite list beside a positive torus row (\lean{torusFinite}).} Let $G$ be a group, $a,b \in G$, $m,n \in \N$ with $m \ge 1$ and $n \ge 1$, and $l = [(e_1,f_1),\dots,(e_k,f_k)]$ a nonempty list ($k \ge 1$) with $d = n \sum_{i=1}^k e_i + m \sum_{i=1}^k f_i$. Then there exists a list $l' = [(e'_1,f'_1),\dots,(e'_k,f'_k)]$ of length $k$ satisfying $|e'_i| \le m(2k + 1) + |d|$ and $0 \le f'_i < n$ for all $1 \le i \le k$, such that
\[
  \bigl(\mathrm{syllables}(a,b,l),\, a^m b^{-n}\bigr) \ac \bigl(\mathrm{syllables}(a,b,l'),\, a^m b^{-n}\bigr) \qquad \text{in } G^2.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), in $Q_{m,n} = G/\ncl{a^m b^{-n}}_G$ the generator images $A,B$ satisfy $A^m = B^n =: Z$, and $Z$ commutes with both $A$ and $B$. Write $e'_i - e_i = m p_i$ and $f'_i - f_i = n q_i$ ($p_i,q_i \in \Z$). Then $A^{e'_i} B^{f'_i} = A^{e_i} B^{f_i} Z^{p_i + q_i}$ in $Q_{m,n}$, so pulling the central powers of $Z$ to the right gives $\mathrm{syllables}(A,B,l') = \mathrm{syllables}(A,B,l) \cdot Z^{\sum_{i=1}^k(p_i + q_i)}$. By~\eqref{eq:torus-weight},
\[
  m n \sum_{i=1}^k (p_i + q_i) = n \sum_{i=1}^k (e'_i - e_i) + m \sum_{i=1}^k (f'_i - f_i) = 0,
\]
and since $mn \neq 0$ in $\Z$ we have $\sum_{i=1}^k (p_i + q_i) = 0$. Hence $\mathrm{syllables}(A,B,l') = \mathrm{syllables}(A,B,l)$ in $Q_{m,n}$, and Lemma~\ref{lem:derived}(2) proves~(1).

For~(2), take least nonnegative remainders $r_i = e_i \bmod m \in [0,m)$ and $s_i = f_i \bmod n \in [0,n)$ ($1 \le i \le k$), and put $S = \sum_{i=1}^k r_i$ and $R = \sum_{i=1}^k s_i$, so $0 \le S \le k(m-1)$ and $0 \le R \le k(n-1)$. Because $e_i \equiv r_i \pmod m$ and $f_i \equiv s_i \pmod n$, the difference $d - nS - mR$ is divisible by $mn$; put $J = (d - nS - mR)/(mn) \in \Z$. Since $k \ge 1$, we may set $e'_1 = r_1 + mJ$, $e'_i = r_i$ for $2 \le i \le k$, and $f'_i = s_i$ for $1 \le i \le k$. Then $m \mid (e'_i - e_i)$, $n \mid (f'_i - f_i)$, and $n \sum_{i=1}^k e'_i + m \sum_{i=1}^k f'_i = n(S + mJ) + mR = d$, so part~(1) gives the desired reachability. Finally, for $i \ge 2$ we have $|e'_i| = r_i < m \le m(2k+1) + |d|$, while for $i = 1$ the bounds $0 \le nS + mR < 2kmn$ and $n \ge 1$ imply $|mJ| = |d - nS - mR|/n \le |d| + 2km$, whence $|e'_1| \le r_1 + |mJ| < m + 2km + |d| = m(2k+1) + |d|$.
\end{proof}

Both side conditions in Propositions~\ref{prop:pattern-finite}(1) and~\ref{prop:torus-finite}(1) are necessary. In Proposition~\ref{prop:pattern-finite}(1), if one drops $\mathrm{downs}(l) = \mathrm{ups}(l) + 1$ at $n = 1$, the two balanced lists $[(1,\mathtt{true}),(0,\mathtt{false})]$ and $[(3,\mathtt{true}),(0,\mathtt{false})]$ have matching signs and first exponents congruent modulo $(1 \cdot 2)^1 = 2$, evaluating to $a$ and $a^3$; in $S_3$ with $a = (1\,2\,3)$ and $b = (1\,2)$ ($D_1(a,b) = 1$), $(a^3, D_1) = (1,1)$ cannot reach $(a, D_1) = ((1\,2\,3),1)$. In Proposition~\ref{prop:torus-finite}(1), if one drops~\eqref{eq:torus-weight} at $(m,n) = (2,3)$, the lists $[(1,0)]$ and $[(3,0)]$ match entrywise modulo $(2,3)$ and evaluate to $a$ and $a^3$, yet in additive $\Z/9\Z$ with $a = 6, b = 1$ ($2a - 3b = 9 \equiv 0 \pmod 9$) one has $(3a, 2a - 3b) = (0,0)$ whereas $(a, 2a - 3b) = (6,0)$. Notice also that neither Proposition~\ref{prop:pattern-finite}(2) nor Proposition~\ref{prop:torus-finite}(2) bounds the reduced word lengths encountered along an arbitrary unrestricted move path when the pivot row is allowed to vary.

\section{Multiplication Costs at Cyclic Levels and Explicit Upper Bounds}\label{sec:upper}

We now turn to the quantitative multiplication-cost models $d_n(N)$ and $c_n(N)$ of Definition~\ref{def:costs} on $\Gamma_N = C_N * \langle b \rangle = \langle a,b \mid a^N = 1 \rangle$ ($N \ge 2$) and $\Gamma_\infty = F(a,b)$. At every level $2 \le N \le \infty$, $(a,b)$ itself has the flexible form $(a^1, a^0 b^1 a^0)$, so $c_n(N) \le d_n(N)$. Conversely, any flexible endpoint $(a^{\eta_1}, a^i b^{\eta_2} a^j)$ (or its swap) reaches $(a,b)$ in at most $|i| + |j|$ charged multiplications in the displayed order, or at most $|i|+|j|+3$ in reversed order, plus free conjugations and inversions: invert the $a^{\eta_1}$ row to $a$ if needed, conjugate $a^i b^{\eta_2} a^j$ by $a^{-i}$ to obtain $b^{\eta_2} a^{i+j}$, strip $a^{i+j}$ in $|i+j| \le |i| + |j|$ signed right multiplications by $a$, invert $b^{\eta_2}$ to $b$ if needed, and if the rows are in reversed order $(b,a)$ perform the eight-move swap of Lemma~\ref{lem:derived}(1) at multiplication cost~$3$. Thus $c_n(N) < \infty$ if and only if $d_n(N) < \infty$ for all $2 \le N \le \infty$, and for every finite $N \ge 2$ Corollary~\ref{cor:finite-order} ensures that both $c_n(N)$ and $d_n(N)$ are finite. The next example shows that the two finite numbers need not coincide.

\begin{example}\label{ex:endpoint-gap}
In $\Gamma_2$ the starting pair $\AK_0(a,b)=(b^{-1},T)$ has $c_0(2)=1<d_0(2)=2$. Indeed, multiplying row~2 by the inverse of row~1 gives $Tb=(ab)a(ab)^{-1}$. Free operations now yield $(b,a)$. At cost zero the absolute $b$-sums stay $(1,1)$, excluding both flexible orders. For the ordered endpoint one multiplication would have to change row~1 to make its $b$-sum zero. Row~2 would still project to $a$ in $C_2$ on killing $b$, whereas the required second row projects to $1$.
For the matching upper bound, invert row~1 and multiply it on the right by row~2 to obtain $(bT,T)$. Invert row~1 again and multiply row~2 by row~1. This gives $((bT)^{-1},b^{-1})$. Invert both rows and conjugate row~1 by $(bab)^{-1}$. Since $bT=(bab)a(bab)^{-1}$, the result is $(a,b)$ at cost two.
\end{example}

Before proving the general transport and limit theorems, we prove the explicit upper bounds~\eqref{eq:ak3-upper} of Theorem~\ref{thm:level-limits}(3) for $\AK(3)$ at all odd levels $N = 4s \pm 1$.

\begin{proposition}\label{prop:explicit-upper}
Let $s \ge 1$ be an integer, $\eta \in \{+1,-1\}$, $N = 4s + \eta \ge 3$, and $u = -\eta s \in \Z$, so that $4u = 1 - \eta N \equiv 1 \pmod N$. In $\Gamma_N = C_N * \langle b \rangle$, one has
\[
  c_3(N) \le s + 6, \qquad
  d_3(N) \le s + 6 + |1 - u| = \begin{cases} 2s + 7 & (N = 4s + 1),\\ 2s + 5 & (N = 4s - 1).\end{cases}
\]
\end{proposition}

\begin{proof}
Recall that multiplication of a recipient row $r$ on the right by $g z^{\pm 1} g^{-1}$, where $z$ is the other current row and $g \in \Gamma_N$, has product cost~$1$: prepare $g z^{\pm 1} g^{-1}$ in the donor slot by free inversion and conjugation, right-multiply once, and restore the donor by free operations. Start from $\AK_3(a,b) = (P_3, T) = (a^3 b^{-4}, a b a b^{-1} a^{-1} b^{-1})$ in $\Gamma_N^2$.

\emph{Stage~1 ($4$ multiplications on row~$1$ beside $T$).} Conjugate $P_3$ by $a$ at cost~$0$ to obtain $r_0 = a^4 b^{-4} a^{-1}$. For $i = 0,1,2,3,4$, set $r_i = a^3 (b^{-1} a^{-i} b)(a b^{i-4} a^{-1}) \in \Gamma_N$, noting that $r_0 = a^4 b^{-4} a^{-1}$ and $r_4 = a^3 b^{-1} a^{-4} b = D_3$. For each $1 \le i \le 4$,
\begin{align*}
  r_{i-1}^{-1} r_i
  &= \bigl(a b^{5-i} a^{-1}\bigr)\bigl(b^{-1} a^{i-1} b\bigr) a^{-3} \cdot a^3 \bigl(b^{-1} a^{-i} b\bigr)\bigl(a b^{i-4} a^{-1}\bigr)\\
  &= \bigl(a b^{4-i}\bigr)\bigl(b a^{-1} b^{-1} a^{-1} b a\bigr)\bigl(a b^{4-i}\bigr)^{-1}\\
  &= \bigl(a b^{4-i} a^{-1} b^{-1}\bigr) T^{-1} \bigl(a b^{4-i} a^{-1} b^{-1}\bigr)^{-1},
\end{align*}
since $(b a)^{-1} T^{-1} (b a) = a^{-1} b^{-1}(b a b a^{-1} b^{-1} a^{-1}) b a = b a^{-1} b^{-1} a^{-1} b a$. Hence four signed conjugate slides beside $T$ carry $(P_3,T)$ to $(D_3,T)$ at cost~$4$.

\emph{Stage~2 ($s$ multiplications on row~$2$ beside $D_3$).} Because $4u \equiv 1 \pmod N$, we have $a^{4u} = a$ in $\Gamma_N$, so $t_0 := a^{4u} b a b^{-1} a^{-1} b^{-1}$ equals $T$. For $0 \le i \le s$, set
\[
  t_i = a^{4(u + \eta i)} b a^{1 - 3\eta i} b^{-1} a^{-1} b^{-1} \in \Gamma_N.
\]
For each $1 \le i \le s$, putting $g_i = b a b a^{-1 + 3\eta(i-1)}$, direct cancellation gives
\[
  t_{i-1}^{-1} t_i = g_i \bigl(b^{-1} a^{4\eta} b a^{-3\eta}\bigr) g_i^{-1} = c_i D_3^{-\eta} c_i^{-1},
\]
where $c_i=g_i$ for $\eta=+1$ and $c_i=g_i a^{-3}$ for $\eta=-1$. Indeed, $D_3^{-1}=b^{-1}a^4ba^{-3}$, whereas $a^{-3}D_3a^3=b^{-1}a^{-4}ba^3$. Thus $s$ slides beside $D_3$ carry $(D_3,T)$ to $(D_3,t_s)$ at cumulative cost $s + 4$. At $i = s$, we have $u + \eta s = 0$ and $1 - 3\eta s = 1 + 3u$, so $t_s = b a^{1 + 3u} b^{-1} a^{-1} b^{-1}$. Conjugating row~$2$ by $a^{-1} b^{-1}$ at cost~$0$ yields
\[
  (a^{-1} b^{-1}) t_s (b a) = a^{3u} b^{-1} = a^{3u - (4u - 1)} b^{-1} = a^{1-u} b^{-1} =: Y \qquad \text{in } \Gamma_N,
\]
since $4u - 1 = -\eta N \equiv 0 \pmod N$.

\emph{Stage~3 ($2$ multiplications on row~$1$ beside $Y$).} Put $r' = a^{u-2} b \in \Gamma_N$. Since $Y^{-1} = b a^{u-1}$, we have
\begin{align*}
  D_3^{-1} r' &= (b^{-1} a^4 b a^{-3})(a^{u-2} b) = (b^{-1} a^4) Y^{-1} (b^{-1} a^4)^{-1},\\
  (r')^{-1} a^{-1} &= b^{-1} a^{1-u} = b^{-1} Y b.
\end{align*}
Two slides beside $Y$ therefore carry $(D_3,Y)$ through $(r',Y)$ to $(a^{-1},Y) = (a^{-1}, a^{1-u} b^{-1})$ at cumulative cost $s + 6$, establishing $c_3(N) \le s + 6$.

\emph{Stage~4 ($|1-u|$ multiplications on row~$2$ beside $a$).} Invert row~$1$ at cost~$0$ to obtain $(a, a^{1-u} b^{-1})$. Because $(a^h b^{-1})^{-1}(a^{h \mp 1} b^{-1}) = b a^{\mp 1} b^{-1}$, $|1-u|$ slides beside $a$ reduce row~$2$ to $b^{-1}$, and one free inversion of row~$2$ reaches $(a,b)$ at cumulative cost $s + 6 + |1 - u|$. When $\eta = +1$ ($N = 4s + 1$), $u = -s \le -1$ so $|1-u| = s + 1$; when $\eta = -1$ ($N = 4s - 1$), $u = s \ge 1$ so $|1-u| = s - 1$.
\end{proof}

\begin{table}[ht]
\centering
\small
\caption{Explicit multiplication-cost upper bounds in $\Gamma_N = C_N * \Z$ for $\AK(3)$ from Proposition~\ref{prop:explicit-upper} (replayed in free-product normal form; optimality not claimed).}\label{tab:sample-levels}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$N = 4s \pm 1$ & $3$ & $5$ & $7$ & $9$ & $35$ & $37$ & $71$ & $73$ & $401$ \\
\midrule
Flexible bound $s + 6$ & $7$ & $7$ & $8$ & $8$ & $15$ & $15$ & $24$ & $24$ & $106$ \\
Ordered bound $s + 6 + |1-u|$ & $7$ & $9$ & $9$ & $11$ & $23$ & $25$ & $41$ & $43$ & $207$ \\
\bottomrule
\end{tabular}
\end{table}

To prove Theorems~\ref{thm:budget-test} and~\ref{thm:level-limits} without restricting conjugator lengths, we record any path of multiplication cost at most $k$ using a fixed number of binary products in the ambient group, tracking conjugacy frames and row orientations for free.

\begin{lemma}\label{lem:frame-recording}
Let $G$ be any group and $(R_0, S_0) \in G^2$.
\begin{enumerate}
\item Suppose an ordinary move sequence in $G^2$ carries $(R_0, S_0)$ to $(R_{\mathrm{end}}, S_{\mathrm{end}})$ with $k' \le k$ positive right multiplications. Then there exist stored sequences $U_0,\dots,U_{k'}$ and $V_0,\dots,V_{k'}$ in $G$ starting at $(U_0,V_0) = (R_0,S_0)$, elements $c_1,\dots,c_{k'}, g, h \in G$, signs $\zeta_1,\dots,\zeta_{k'}, \varepsilon, \delta \in \{+1,-1\}$, and recipient indices $i_1,\dots,i_{k'} \in \{1,2\}$ matching the $k'$ charged steps such that for each $1 \le m \le k'$:
\begin{align}
  (U_m, V_m) &= \bigl(U_{m-1}\cdot (c_m V_{m-1}^{\zeta_m} c_m^{-1}),\, V_{m-1}\bigr) &&\text{if } i_m = 1,\nonumber\\
  (U_m, V_m) &= \bigl(U_{m-1},\, V_{m-1}\cdot (c_m U_{m-1}^{\zeta_m} c_m^{-1})\bigr) &&\text{if } i_m = 2,\label{eq:frame-step}
\end{align}
and at the end $R_{\mathrm{end}} = g U_{k'}^\varepsilon g^{-1}$ and $S_{\mathrm{end}} = h V_{k'}^\delta h^{-1}$. Write $D_{m-1}$ for the stored donor. Expressing each update~\eqref{eq:frame-step} via three binary group products ($W_{m,1} = c_m D_{m-1}^{\zeta_m}$, $W_{m,2} = W_{m,1} c_m^{-1}$, and the updated row product) and the two endpoint conjugations via two binary products each ($Z_1 = g U_{k'}^\varepsilon$, $R_{\mathrm{end}} = Z_1 g^{-1}$, and $Z_2 = h V_{k'}^\delta$, $S_{\mathrm{end}} = Z_2 h^{-1}$) records the entire path in $3k' + 4 \le 3k + 4$ binary equalities $X Y = Z$ in $G$ (plus group inversions, which require no products).
\item Conversely, if $\Phi \colon \mathcal{S} \to G'$ is any map from a subset $\mathcal{S} \subseteq G$ closed under inversion and containing all inputs and outputs of those $3k' + 4$ recorded products into a group $G'$ such that $\Phi(u^{-1}) = \Phi(u)^{-1}$ for all $u \in \mathcal{S}$ and $\Phi(X)\Phi(Y) = \Phi(Z)$ for each recorded equality $X Y = Z$, then $\bigl(\Phi(R_0),\Phi(S_0)\bigr)$ reaches $\bigl(\Phi(R_{\mathrm{end}}),\Phi(S_{\mathrm{end}})\bigr)$ in $(G')^2$ with multiplication cost at most $k' \le k$, using the identical sequence $i_1,\dots,i_{k'}$ of charged recipient/donor row choices.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), maintain along the ordinary move sequence in $G^2$ a representation of the current physical pair $(R,S)$ in the form
\[
  R = g U^\varepsilon g^{-1}, \qquad S = h V^\delta h^{-1} \qquad (g,h,U,V \in G,\ \varepsilon,\delta \in \{\pm 1\}),
\]
initialized at $U = R_0$, $V = S_0$, $g = h = 1$, $\varepsilon = \delta = +1$. On an uncharged move on row~$1$, inversion toggles $\varepsilon \mapsto -\varepsilon$ and conjugation by $q \in G$ updates $g \mapsto q g$, leaving $(U,V)$ untouched; row~$2$ behaves symmetrically. On the $m$-th positive right multiplication, assume $i_m = 1$ (the case $i_m = 2$ is identical with the roles of the two rows exchanged), so $R_{\mathrm{new}} = R S = (g U^\varepsilon g^{-1})(h V^\delta h^{-1})$. Put $c = g^{-1} h \in G$. If $\varepsilon = +1$, then
\[
  R_{\mathrm{new}} = g \bigl(U \cdot c V^\delta c^{-1}\bigr) g^{-1},
\]
so setting $U_{\mathrm{new}} = U(c V^\delta c^{-1})$, $\zeta_m = \delta$, $g_{\mathrm{new}} = g$, and $\varepsilon_{\mathrm{new}} = +1$ preserves the representation. If $\varepsilon = -1$, note the exact group identity
\begin{align*}
  (g U^{-1})\bigl(U \cdot c V^{-\delta} c^{-1}\bigr)^{-1}(g U^{-1})^{-1}
  &= g U^{-1}\bigl(c V^\delta c^{-1} U^{-1}\bigr) U g^{-1}\\
  &= g U^{-1} c V^\delta c^{-1} g^{-1} = R_{\mathrm{new}},
\end{align*}
so setting $U_{\mathrm{new}} = U(c V^{-\delta} c^{-1})$, $\zeta_m = -\delta$, $g_{\mathrm{new}} = g U^{-1}$, and $\varepsilon_{\mathrm{new}} = -1$ again preserves the representation. After all $k'$ charged steps we obtain~\eqref{eq:frame-step} and the two endpoint conjugations, using $3k' + 4 \le 3k + 4$ binary products.

For~(2), since $\Phi$ respects inversion on $\mathcal{S}$ and preserves each recorded binary product, the images $U'_m = \Phi(U_m)$ and $V'_m = \Phi(V_m)$ in $G'$ satisfy~\eqref{eq:frame-step} with $c'_m = \Phi(c_m)$, and end with $\Phi(g)(U'_{k'})^\varepsilon \Phi(g)^{-1} = \Phi(R_{\mathrm{end}})$ and $\Phi(h)(V'_{k'})^\delta \Phi(h)^{-1} = \Phi(S_{\mathrm{end}})$. In $(G')^2$, for $m = 1,\dots,k'$ in turn, prepare $c'_m (D'_{m-1})^{\zeta_m} (c'_m)^{-1}$ in the donor row by at most two free inversions and one free conjugation, right-multiply recipient row $i_m$ once by the donor row (cost~$1$), and restore the donor row by free operations; after step~$k'$, apply free inversions (if $\varepsilon = -1$ or $\delta = -1$) and free conjugations by $\Phi(g)$ and $\Phi(h)$ to reach $(\Phi(R_{\mathrm{end}}), \Phi(S_{\mathrm{end}}))$ in $k'$ charged steps with recipient list $i_1,\dots,i_{k'}$.
\end{proof}

\section{Odd Syllable Transport, Periodicity, and Asymptotic Limits}\label{sec:transport}

Every element $U$ of the free product $\Gamma_N = C_N * \langle b \rangle = \langle a,b \mid a^N = 1 \rangle$ ($N \ge 2$) admits a unique reduced alternating normal form $U = s_1 s_2 \cdots s_\ell$ ($\ell \ge 0$), where each syllable $s_\nu$ is either $a^u$ with $u \in (\Z/N\Z) \setminus \{0\}$ or $b^e$ with $e \in \Z \setminus \{0\}$, and no two adjacent syllables belong to the same free factor~\cite[Chapter~IV, Theorem~1.2, p.~175]{LS1977}. Indeed, successively multiply adjacent syllables of the same factor and erase identities. For uniqueness let each factor act on reduced strings by prepending its element, combining with the first syllable if necessary and deleting an identity. Two successive actions in one factor agree with the action of the product by associativity, including when the first syllable disappears. Thus the free product acts and each reduced word sends the empty string to the string spelling that word. This works for any number of factors. Given a target group $G'$ generated by an element $\hat{a} \in G'$ and an infinite-order element $b \in G'$---specifically either $G' = \Gamma_M = \langle \hat{a},b \mid \hat{a}^M = 1 \rangle$ with coefficient group $E = \Z/M\Z$ ($M \ge 2$), or $G' = F(x,b)$ with $\hat{a} = x$ and coefficient group $E = \Z$---let $\phi \colon \Z/N\Z \to E$ be an odd function, meaning
\begin{equation}\label{eq:odd-map}
  \phi(0) = 0 \qquad \text{and} \qquad \phi(-u) = -\phi(u) \quad \text{for all } u \in \Z/N\Z.
\end{equation}
Define the syllable replacement $\sigma_\phi$ on individual syllables of $\Gamma_N$ by $\sigma_\phi(b^e) = b^e \in G'$ and $\sigma_\phi(a^u) = \hat{a}^{\phi(u)} \in G'$ (well-defined because $\hat{a}^M = 1$ when $E = \Z/M\Z$), and extend $\sigma_\phi$ to all of $\Gamma_N$ by multiplying the replaced normal-form syllables in the group $G'$:
\begin{equation}\label{eq:Phi-def}
  \Phi_\phi(U) = \sigma_\phi(s_1)\cdots\sigma_\phi(s_\ell) \in G' \quad (U = s_1 \cdots s_\ell \text{ in normal form}).
\end{equation}
Although $\Phi_\phi$ is generally not a group homomorphism, associativity in $G'$ reduces preservation of any finite list of products to one homogeneous three-term equation per $C_N$-syllable merge.

\begin{lemma}\label{lem:join-table}
Fix $n \in \Z$, a budget $k \ge 0$, the constants $t, R, D$ of~\eqref{eq:budget-consts}, an integer $N > D$, and a path of multiplication cost $k' \le k$ in $\Gamma_N^2$ from $\AK_n(a,b)$ to an ordered or flexible target, recorded by at most $t = 3k + 4$ binary products $X Y = Z$ as in Lemma~\ref{lem:frame-recording}\textup{(1)}. There exists an integer matrix $H$ with $m \le 3t + 2$ columns and a column vector $v \in \Z^{\mathrm{rows}}$ such that:
\begin{enumerate}
\item $H$ consists of at most $t$ homogeneous rows of $\ell^1$ norm at most $3$ (with right-hand entry $0$ in $v$), at most one homogeneous involution row $2 z_{j_0} = 0$ (present only when $N$ is even, with right-hand entry $0$ in $v$), and at most two unit-vector coordinate rows $\pm e_{j_1}$ and $\pm e_{j_2}$ ($j_1,j_2 \neq j_0$) with respective entries $1$ and $n$ in $v$ (omitting the second coordinate row when $n = 0$).
\item For $E = \Z/N\Z$, the system $H z = 1 \cdot v$ in $E$ has a solution.
\item For any $M \ge 2$ (with $E = \Z/M\Z$, $q = 1$, $G' = \Gamma_M$, $\hat{a} = a_M$) or any integer $r \ge 1$ (with $E = \Z$, $q = r$, $G' = F(x,b)$, $\hat{a} = x$), every solution $z$ of $H z = q v$ over $E$ defines an odd map $\phi \colon \Z/N\Z \to E$ such that $\Phi_\phi$ satisfies $\Phi_\phi(U^{-1}) = \Phi_\phi(U)^{-1}$ for all $U \in \Gamma_N$, preserves all recorded products $X Y = Z$, sends $\AK_n(a,b)$ to $\AK_n(\hat{a}^q,b)$, and sends the endpoint pair to $(\hat{a}^q,b)$ (ordered case) or to $(\hat{a}^{\pm q}, \hat{a}^{i'} b^{\pm 1} \hat{a}^{j'})$ up to the original choice of row order for some $i',j' \in \Z$ (flexible case).
\end{enumerate}
\end{lemma}

\begin{proof}
Partition $(\Z/N\Z) \setminus \{0\}$ into sign classes $\{u,-u\}$. Each non-involution class ($2u \not\equiv 0 \pmod N$) has a unique representative $u \in \{1,\dots,\lfloor(N-1)/2\rfloor\}$; when $N$ is even there is also one involution class $\{N/2\}$ satisfying $-(N/2) \equiv N/2 \pmod N$. An arbitrary function $\phi \colon \Z/N\Z \to E$ satisfies~\eqref{eq:odd-map} if and only if $\phi(0) = 0$, $\phi(-u) = -\phi(u)$ on every non-involution class, and $2\phi(N/2) = 0$ in $E$ when $2 \mid N$. Under~\eqref{eq:odd-map}, every syllable $s$ of $\Gamma_N$ satisfies $\sigma_\phi(s^{-1}) = \sigma_\phi(s)^{-1}$ in $G'$: this is immediate for $s = b^e$ and for non-involution $s = a^u$ ($\hat{a}^{\phi(u)}\hat{a}^{\phi(-u)} = \hat{a}^0 = 1$), while for $s = a^{N/2} = s^{-1}$ it reads $\hat{a}^{\phi(N/2)}\hat{a}^{\phi(N/2)} = \hat{a}^{2\phi(N/2)} = 1$. Since the normal form of $U^{-1}$ is $s_\ell^{-1}\cdots s_1^{-1}$, reversing the product in~\eqref{eq:Phi-def} gives $\Phi_\phi(U^{-1}) = \Phi_\phi(U)^{-1}$ for every $U \in \Gamma_N$.

Consider now one recorded equality $X Y = Z$ in $\Gamma_N$. Write $X$ and $Y$ in reduced alternating normal form and strip the longest common cancelling interface of whole inverse syllables:
\[
  X = u_1 \cdots u_\alpha \, s_\rho \cdots s_1, \quad Y = s_1^{-1} \cdots s_\rho^{-1} \, w_1 \cdots w_\beta,
\]
where, if $\alpha \ge 1$ and $\beta \ge 1$, the adjacent inner syllables $u_\alpha$ and $w_1$ are \emph{not} inverses in $\Gamma_N$. Because $\sigma_\phi(s_\nu)\sigma_\phi(s_\nu^{-1}) = 1$ in $G'$ for $1 \le \nu \le \rho$, associativity in $G'$ gives
\[
  \Phi_\phi(X)\Phi_\phi(Y) = \sigma_\phi(u_1)\cdots\sigma_\phi(u_\alpha)\sigma_\phi(w_1)\cdots\sigma_\phi(w_\beta).
\]
There are three cases for the reduced normal form of $Z = X Y$ in $\Gamma_N$:
\begin{itemize}
\item If $\alpha = 0$, or $\beta = 0$, or $u_\alpha$ and $w_1$ lie in different free factors, no further reduction occurs in $\Gamma_N$, so $Z$ has normal form $u_1\cdots u_\alpha w_1\cdots w_\beta$ and $\Phi_\phi(Z) = \Phi_\phi(X)\Phi_\phi(Y)$ identically (even if $\phi$ vanishes on some syllables and induces secondary cancellations inside $G'$).
\item If $u_\alpha = b^e$ and $w_1 = b^{e'}$, then $e + e' \neq 0$ (as $u_\alpha \neq w_1^{-1}$), so $Z$ has normal form $u_1\cdots u_{\alpha-1} b^{e+e'} w_2\cdots w_\beta$, and $\sigma_\phi(b^e)\sigma_\phi(b^{e'}) = b^{e+e'} = \sigma_\phi(b^{e+e'})$ gives $\Phi_\phi(Z) = \Phi_\phi(X)\Phi_\phi(Y)$ identically.
\item If $u_\alpha = a^u$ and $w_1 = a^w$ with $u,w \in (\Z/N\Z) \setminus \{0\}$, then $u + w \not\equiv 0 \pmod N$ (as $u_\alpha \neq w_1^{-1}$), so $a^{u+w}$ is a nonidentity syllable in $C_N$ separating $u_{\alpha-1}$ from $w_2$, and $Z$ has normal form $u_1\cdots u_{\alpha-1} a^{u+w} w_2\cdots w_\beta$. Therefore $\Phi_\phi(Z) = \Phi_\phi(X)\Phi_\phi(Y)$ holds whenever
\begin{equation}\label{eq:merge-eq}
  \phi(u) + \phi(w) - \phi(u + w) = 0 \qquad \text{in } E.
\end{equation}
\end{itemize}

Because $N > D = 2(1 + |n|)3^t \ge 162(1 + |n|)$, we have $1 < N/2$ and, whenever $n \neq 0$, $1 \le |n| < N/2$. Hence neither $1 \bmod N$ nor $n \bmod N$ ($n \neq 0$) vanishes or equals $N/2 \bmod N$. Retain one variable $z_j$ for each sign class $\{u,-u\}$ occurring among the merge triples~\eqref{eq:merge-eq} of the $\le t$ recorded products together with $\{ \pm 1 \}$ and (when $n \neq 0$) $\{ \pm |n| \}$, setting $\phi = 0$ on all unreferenced sign classes (so $m \le 3t + 2$, and if $2 \mid N$ with $N/2$ unreferenced then $2\phi(N/2) = 0$ holds automatically). Expressing each of the at most $t$ merge equations~\eqref{eq:merge-eq} in the variables $z_j$ gives a homogeneous row of $\ell^1$ norm at most $3$ (even if two or three of $\{u,w,u+w\}$ share a sign class); if $2 \mid N$ and $N/2$ is referenced at index $j_0$, include the involution row $2 z_{j_0} = 0$; and add the unit-vector pin row $z_{j_1} = q$ for $\phi(1) = q$ together with $(\mathrm{sgn}\,n) z_{j_2} = n q$ for $\phi(n \bmod N) = n q$ when $n \neq 0$. This constructs $(H,v)$ satisfying~(1).

For~(2), choosing $z_j = u_j \bmod N$ for each referenced representative $u_j \in \{1,\dots,\lfloor N/2\rfloor\}$ agrees on every retained class with the identity on $\Z/N\Z$, which satisfies~\eqref{eq:merge-eq}, $2(N/2) \equiv 0 \pmod N$ for even $N$, $\phi(1) \equiv 1 \pmod N$, and $\phi(n \bmod N) \equiv n \pmod N$.

For~(3), check the initial and terminal rows under $\Phi_\phi$ when $H z = q v$. Since $1 < N/2$, $T(a,b) = a b a b^{-1} a^{-1} b^{-1}$ is already in normal form in $\Gamma_N$, and $\phi(\pm 1) = \pm q$ gives $\Phi_\phi(T(a,b)) = \hat{a}^q b \hat{a}^q b^{-1} \hat{a}^{-q} b^{-1} = T(\hat{a}^q,b)$. For $P_n(a,b) = a^n b^{-(n+1)}$: if $n \notin \{0,-1\}$, then $0 < |n| < N/2$ and $-(n+1) \neq 0$, so $P_n(a,b)$ has two-syllable normal form $(a^{n \bmod N}, b^{-(n+1)})$ and $\phi(n \bmod N) = n q$ gives $\Phi_\phi(P_n(a,b)) = \hat{a}^{nq} b^{-(n+1)} = P_n(\hat{a}^q,b)$; at $n = 0$, $P_0(a,b) = b^{-1}$ maps to $b^{-1} = P_0(\hat{a}^q,b)$; at $n = -1$, $P_{-1}(a,b) = a^{-1}$ maps to $\hat{a}^{-q} = P_{-1}(\hat{a}^q,b)$. At the ordered endpoint $(a,b)$, $\Phi_\phi(a) = \hat{a}^q$ and $\Phi_\phi(b) = b$. At a flexible endpoint $(a^{\eta_1}, a^i b^{\eta_2} a^j)$ ($\eta_1,\eta_2 \in \{\pm 1\}$), $\Phi_\phi(a^{\eta_1}) = \hat{a}^{\eta_1 q}$, while reducing $i,j \bmod N$ gives a normal form of $a^i b^{\eta_2} a^j$ with $b^{\eta_2}$ flanked by either empty or single $C_N$-syllables, which $\Phi_\phi$ maps to $\hat{a}^{i'} b^{\eta_2} \hat{a}^{j'}$ for integers $i',j' \in \Z$.
\end{proof}

\begin{lemma}\label{lem:minor-smith}
Under the hypotheses and notation of Lemma~\ref{lem:join-table} (in particular $N > D = 2(1+|n|)R$ with $R = 3^t$ and $L = \lcm(1,2,\dots,2R)$):
\begin{enumerate}
\item The linear system $H z = v$ is consistent over $\Q$, and there exist an integer $r$ with $1 \le r \le R$ and an integer vector $y \in \Z^m$ satisfying $H y = r v$.
\item For every integer $M \ge 2$, solvability of $H z \equiv v \pmod M$ over $\Z/M\Z$ depends only on $\gcd(M,L)$, and when $L \mid M$ it is equivalent to solvability of $H z = v$ over $\Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $s = \rk_{\Q}(H)$. Each of the at most $t$ merge rows of $H$ has $\ell^1$ norm at most $3$ and hence Euclidean $\ell^2$ norm at most $3$ (the integer partitions of $\le 3$ have $\sum c_\nu^2 \le 9$); the optional involution row $2 z_{j_0}$ has $\ell^2$ norm $2$; and the at most two coordinate rows have $\ell^2$ norm $1$. By Hadamard's inequality, every square minor of $H$ has absolute value at most $2 \cdot 3^t \cdot 1^2 = 2R$. For any $(s+1) \times (s+1)$ submatrix $B$ of the augmented matrix $(H \mid v)$: if $B$ omits the final column $v$, then $\det B = 0$ over $\Z$ since $\rk_{\Q}(H) = s$; if $B = (H_{I,J} \mid v_I)$ for $(s+1)$ rows $I$ and $s$ columns $J$ of $H$, Laplace expansion along $v_I$---whose possible nonzero entries are $1$ and $n$ from the coordinate rows---gives
\[
  \bigl|\det(H_{I,J} \mid v_I)\bigr| \le (1 + |n|) \cdot 2R = D < N.
\]
On the other hand, Lemma~\ref{lem:join-table}(2) furnishes $z^{(0)} \in \Z^m$ such that $v_I \equiv H_I z^{(0)} = \sum_{l=1}^m z^{(0)}_l H_{I,\{l\}} \pmod N$. By multilinearity of the determinant in the last column,
\[
  \det(H_{I,J} \mid v_I) \equiv \sum_{l=1}^m z^{(0)}_l \det(H_{I,J} \mid H_{I,\{l\}}) = 0 \pmod N,
\]
because for $l \in J$ the determinant has a repeated column and for $l \notin J$ it is up to sign an $(s+1) \times (s+1)$ minor of $H$, which vanishes over $\Z$. Since $|\det(H_{I,J} \mid v_I)| \le D < N$, it follows that $\det(H_{I,J} \mid v_I) = 0$ over $\Z$. Thus $\rk_{\Q}(H \mid v) = \rk_{\Q}(H) = s$, so $H z = v$ is consistent over $\Q$.

In every rational solution $z \in \Q^m$ of $H z = v$, the involution row $2 z_{j_0} = 0$ (if present) forces $z_{j_0} = 0$. Deleting that row and column $j_0$ leaves a rationally consistent system $H' z' = v'$ whose matrix $H'$ contains only $\le t$ rows of $\ell^2$ norm $\le 3$ and $\le 2$ rows of $\ell^2$ norm $1$ (since $j_1,j_2 \neq j_0$). Every square minor of $H'$ therefore has absolute value at most $3^t = R$. Let $s' = \rk_{\Q}(H')$. If $s' = 0$, then $v' = 0$ and $y = 0$ solves $H y = r v$ with $r = 1$. If $s' \ge 1$, choose an $s' \times s'$ nonsingular submatrix $M' = H'_{I',J'}$ of $H'$, and put $r = |\det M'| \in \Z$, so $1 \le r \le R$. Because $\rk_{\Q}(H'_{*,J'}) = s' = \rk_{\Q}(H' \mid v')$, setting $z'_j = 0$ for $j \notin J'$ and solving $M' z'_{J'} = v'_{I'}$ gives a rational solution of the full system $H' z' = v'$; by Cramer's rule, $r z'_{J'} = (\mathrm{sgn}\det M')\operatorname{adj}(M') v'_{I'} \in \Z^{s'}$. Restoring $y_{j_0} = 0$ gives $y = r z \in \Z^m$ with $H y = r v$, proving~(1).

For~(2), let $U H V = S = \operatorname{diag}(d_1,\dots,d_s,0,\dots,0)$ be the Smith normal form of $H$ over $\Z$, with $U,V$ unimodular over $\Z$ and positive invariant factors $d_1 \mid \cdots \mid d_s$. Each $d_i$ divides $d_1\cdots d_s$, which divides every nonzero $s \times s$ minor of $H$; since those minors have magnitude at most $2R$, every $d_i$ divides $L = \lcm(1,2,\dots,2R)$. Put $v^* = U v$. Because $H z = v$ is consistent over $\Q$, $S(V^{-1} z) = v^*$ is consistent over $\Q$, so $v^*_i = 0$ for all $i > s$ over $\Z$. Unimodularity of $U$ and $V$ therefore makes $H z \equiv v \pmod M$ equivalent to $d_i y_i \equiv v^*_i \pmod M$ for $1 \le i \le s$, i.e., to
\[
  \gcd(d_i, M) \mid v^*_i \qquad (1 \le i \le s).
\]
Since $d_i \mid L$, we have $\gcd(d_i, M) = \gcd\bigl(d_i, \gcd(M,L)\bigr)$, which depends only on $\gcd(M,L)$; when $L \mid M$, $\gcd(d_i, M) = d_i$, reducing the condition to $d_i \mid v^*_i$ ($1 \le i \le s$), which is integral solvability of $H z = v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:budget-test}]
For the forward direction of~(1), suppose $N > D$ and $f(N) \le k$. Record a witnessing path in $\Gamma_N^2$ by Lemma~\ref{lem:frame-recording}(1), form $(H,v)$ by Lemma~\ref{lem:join-table}, and apply Lemma~\ref{lem:minor-smith}(1) to obtain $1 \le r \le R$ and $y \in \Z^m$ solving $H y = r v$. By Lemma~\ref{lem:join-table}(3) and Lemma~\ref{lem:frame-recording}(2), $\Phi_\phi$ transports the path to $F(x,b)^2$ from $\AK_n(x^r,b)$ to the corresponding substituted target at cost at most $k$, retaining the charged row choices, so $g(r) \le k$. Conversely, suppose $g(r) \le k$ for some $r \ge 1$, and let $M \ge 2$ satisfy $\gcd(M,r) = 1$. Choose $u \in \Z$ with $u r \equiv 1 \pmod M$, and define a group homomorphism $\psi \colon F(x,b) \to \Gamma_M$ by $\psi(x) = a^u$ and $\psi(b) = b$. Then $\psi(x^r) = a^{ur} = a$ in $\Gamma_M$, so $\psi$ maps $\AK_n(x^r,b)$ to $\AK_n(a,b)$, maps $(x^r,b)$ to $(a,b)$, maps $(x^{\pm r}, x^i b^{\pm 1} x^j)$ to $(a^{\pm 1}, a^{ui} b^{\pm 1} a^{uj})$, and carries every ordinary move in $F(x,b)^2$ to the corresponding ordinary move in $\Gamma_M^2$ without increasing multiplication cost; hence $f(M) \le k$.

For~(2), by symmetry assume $N,M > D$, $\gcd(N,L) = \gcd(M,L)$, and $f(N) \le k$. Form $(H,v)$ at level $N$ by Lemma~\ref{lem:join-table}. Because $H z \equiv v \pmod N$ is solvable (Lemma~\ref{lem:join-table}(2)) and $\gcd(M,L) = \gcd(N,L)$, Lemma~\ref{lem:minor-smith}(2) yields a solution of $H z \equiv v \pmod M$, which transports the path to $\Gamma_M^2$ at cost at most $k$ with the same charged row choices by Lemmas~\ref{lem:join-table}(3) and~\ref{lem:frame-recording}(2).

For~(3), $f(\infty) = g(1) \le k$ implies $f(N) \le k$ for every $N \ge 2$ by~(1) at $r = 1$. Conversely, if $N > D$, $L \mid N$, and $f(N) \le k$, then $(H,v)$ from level $N$ satisfies $H z \equiv v \pmod N$ and $L \mid N$, so Lemma~\ref{lem:minor-smith}(2) yields an integral solution of $H z = v$ ($q = 1$), transporting the path to $F(x,b)^2$ at $r = 1$ with $g(1) \le k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:level-limits}]
Part~(3) was proved in Proposition~\ref{prop:explicit-upper}. For~(1), put $h = \min_{r \ge 1} g(r) \in \Z_{\ge 0} \cup \{\infty\}$. For every finite integer $k < h$, no $1 \le r \le R$ can satisfy $g(r) \le k$, so Theorem~\ref{thm:budget-test}(1) forces $f(N) > k$ for every $N > D = 2(1+|n|)3^{3k+4}$. Hence $\liminf_{N \to \infty} f(N) \ge h$. If $h = \infty$, then $\lim_{N \to \infty} f(N) = \infty = h$. If $h < \infty$, pick $r_0 \ge 1$ with $g(r_0) = h$; by the converse part of Theorem~\ref{thm:budget-test}(1), every prime $p > r_0$ satisfies $\gcd(p,r_0) = 1$ and hence $f(p) \le h$. Together with $\liminf_{N \to \infty} f(N) \ge h$, this gives $\liminf_{N \to \infty} f(N) = \lim_{p \to \infty} f(p) = h$. Next, $f(N) \le g(1)$ holds for every $N \ge 2$ by descent ($r = 1$), so $\limsup_{N \to \infty} f(N) \le \sup_{N \ge 2} f(N) \le g(1)$. Conversely, for every finite integer $k < g(1)$, Theorem~\ref{thm:budget-test}(3) shows that $f(mL) > k$ for all sufficiently large integers $m$ (specifically whenever $mL > D$), whence $\limsup_{N \to \infty} f(N) \ge g(1)$, proving~\eqref{eq:two-limits}. Along $N_m = \lcm(1,\dots,m)$, if $f(N_m) \le K < \infty$ for all $m \ge 2$, choosing $m \ge \max(2R(K), D(K) + 1)$ gives $N_m \ge m > D(K)$ and $L(K) \mid N_m$, so $g(1) \le K$ by Theorem~\ref{thm:budget-test}(3); the converse follows from $f(N_m) \le g(1)$.

For~(2), if $\min_{r \ge 1} g(r) = \infty$, let $N \ge 2$ be arbitrary. Because $k := f(N)$ is finite by Corollary~\ref{cor:finite-order}, Theorem~\ref{thm:budget-test}(1) forces $N \le D = 2(1+|n|)3^{3k+4}$, i.e., $3^{3k+4} \ge N/(2(1+|n|))$; taking base-$3$ logarithms gives~\eqref{eq:log-lower}. If instead $h = \min_{r \ge 1} g(r) < \infty$ while $g(1) = \infty$, choose $r_0 \ge 1$ with $g(r_0) = h$. Then $f(N) \le h$ for every $N \ge 2$ coprime to $r_0$, a set of positive natural density $\varphi(r_0)/r_0 > 0$ containing all primes $p \nmid r_0$. Meanwhile, for every finite budget $k \ge 0$, every $m \ge \max(2R(k), D(k) + 1)$ satisfies $m! \ge N_m > D(k)$ and $L(k) \mid N_m \mid m!$, so $f(m!) > k$ and $f(N_m) > k$ by Theorem~\ref{thm:budget-test}(3).
\end{proof}

\begin{proposition}\label{prop:density-decidability}
Fix $n \in \Z$, a budget $k \ge 0$, and let $(f,g)$ denote either $(d_n,g_{n,\mathrm{ord}})$ or $(c_n,g_{n,\mathrm{flex}})$, with $D,L$ as in~\eqref{eq:budget-consts}. Let $p > D$ be any fixed prime, and set $\mathcal{D}_k = \{d \in \Z_{\ge 1} : d \mid L \text{ and } f(d p) \le k\}$.
\begin{enumerate}
\item The set $\mathcal{D}_k$ is closed under taking positive divisors, an integer $N > D$ satisfies $f(N) \le k$ if and only if $\gcd(N,L) \in \mathcal{D}_k$, and the natural density of $S_k = \{N \ge 2 : f(N) \le k\}$ exists and equals
\begin{equation}\label{eq:exact-density}
  \lim_{X \to \infty} \frac{|S_k \cap [2,X]|}{X} = \frac{1}{L}\sum_{d \in \mathcal{D}_k} \varphi(L/d).
\end{equation}
This density equals~$1$ if and only if $g(1) \le k$, and is strictly positive if and only if $f(q) \le k$ for every prime $q > D$.
\item For each fixed budget $k \ge 0$, the finite set $S_k \cap [2,D]$ and the divisor set $\mathcal{D}_k$---and hence membership in $S_k$ for all $N \ge 2$---are algorithmically decidable.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), because $p > D$ is prime, $p$ exceeds $2R$ and is therefore coprime to $L = \lcm(1,\dots,2R)$; thus for every $d \mid L$ we have $d p > D$ and $\gcd(d p, L) = d$. By Theorem~\ref{thm:budget-test}(2), for any $N > D$ putting $d = \gcd(N,L)$ gives $f(N) \le k \Leftrightarrow f(d p) \le k \Leftrightarrow d \in \mathcal{D}_k$. If $d \in \mathcal{D}_k$ and $d' \mid d$, then $d' p \mid d p$, so the canonical quotient map $\Gamma_{d p} \twoheadrightarrow \Gamma_{d' p}$ sends a path of cost at most $k$ at level $d p$ to one at level $d' p$, proving $d' \in \mathcal{D}_k$. Above $D$, the map $N \mapsto \gcd(N,L)$ is periodic of period $L$, and for each divisor $d \mid L$ exactly $\varphi(L/d)$ residue classes $N \bmod L$ satisfy $\gcd(N,L) = d$ (namely $d m$ with $1 \le m \le L/d$ and $\gcd(m,L/d) = 1$). Summing over $d \in \mathcal{D}_k$ yields~\eqref{eq:exact-density}, since altering $[2,D]$ does not affect natural density. Because $\sum_{d \mid L} \varphi(L/d) = L$ and $\varphi(L/d) > 0$ for every $d \mid L$, the density~\eqref{eq:exact-density} equals~$1$ if and only if $L \in \mathcal{D}_k$, which by Theorem~\ref{thm:budget-test}(3) at $N = L p > D$ is equivalent to $g(1) \le k$. Similarly, the density is positive if and only if $\mathcal{D}_k \neq \varnothing$, which by divisor closure is equivalent to $1 \in \mathcal{D}_k$, i.e., $f(q) \le k$ for every prime $q > D$ (as $\gcd(q,L) = 1$).

For~(2), by~(1) it suffices to decide $f(N) \le k$ for each fixed integer $N$ in the finite test list $\{2,\dots,D\} \cup \{d p : d \mid L\}$. Fix such an $N \ge 2$. By Lemma~\ref{lem:frame-recording}, $f(N) \le k$ holds if and only if for some $0 \le k' \le k$, some recipient choice $(i_1,\dots,i_{k'}) \in \{1,2\}^{k'}$, some sign tuple $(\zeta_1,\dots,\zeta_{k'},\varepsilon,\delta) \in \{\pm 1\}^{k'+2}$, and (in the flexible case) one of the two endpoint row orders, one $a$-sign and one $b$-sign $\eta_1,\eta_2 \in \{\pm 1\}$, and two flank residues $i_0, j_0 \in \{0,\dots,N-1\}$, the resulting finite system of word equations in the unknowns $c_1,\dots,c_{k'},\allowbreak g,\allowbreak h,\allowbreak U_1,\dots,U_{k'},\allowbreak V_1,\dots,V_{k'} \in \Gamma_N$ with constants in $\Gamma_N$ admits a solution in $\Gamma_N$. The kernel of the map $\Gamma_N\to C_N$ killing $b$ is free on $a^i b a^{-i}$, $0\le i<N$. Moving all powers of $a$ to the right proves generation. In a reduced product of nonzero powers of these generators with adjacent indices distinct, the intervening powers of $a$ are nontrivial, so a $b$-syllable survives. Thus we have a free subgroup of index $N$. Dahmani and Guirardel~\cite[Theorem~3, arXiv p.~4]{DG2010} decide each branch with its specified constants.
\end{proof}

\begin{remark}\label{rem:transport-controls}
A large prime alone cannot ensure integral lifting of general equations. Whether the prime and supremum limits in~\eqref{eq:two-limits} differ for $\AK(3)$ remains open.
\begin{enumerate}
\item For a single equation, $X^2 = a$ is solvable in $\Gamma_N$ at every odd order $N$ ($X = a^{(N+1)/2}$) and at every prime $p > 2$, yet has no solution in $F(a,b)$ by abelianization (while $X^2 = x^2$ is solvable after the power substitution $a \mapsto x^2$, $r = 2$); similarly $X^4 = a^2$ is solvable in $\Gamma_N$ precisely when $4 \nmid N$. Indeed, projection to $C_N$ forces $4j\equiv2\pmod N$, solvable precisely when $\gcd(4,N)\mid2$, and then $X=a^j$ works. These examples concern general systems. They give no separation for the particular paths of Theorem~\ref{thm:budget-test}.
\item Proposition~\ref{prop:density-decidability}(2) decides the level set at each fixed budget. We obtain no cutoff in $k$ deciding whether $g(1)<\infty$ for $\AK(3)$.
\end{enumerate}
\end{remark}

\section{Multiple Cyclic Factors and Marked Stabilization Padding}\label{sec:multi}

The odd-syllable transport of Section~\ref{sec:transport} extends to ordered $s$-tuples in any finite rank $m \ge 1$ when an arbitrary nonempty subset of basis letters is given finite order $N$, even in the presence of an arbitrary finite number of fresh infinite cyclic generator--relator pairs appended at both ends.

Fix integers $m \ge 1$ and $s \ge 1$, let $F_m = F(x_1,\dots,x_m)$, and select a nonempty subset $I \subseteq \{1,\dots,m\}$. For each integer $N \ge 2$ and integer $h \ge 0$, form the free product
\[
  \Gamma_{N,I,h} = \Bigl(\bigast_{i \in I} \langle a_i \mid a_i^N = 1 \rangle\Bigr) * \Bigl(\bigast_{j \notin I} \langle x_j \rangle\Bigr) * \Bigl(\bigast_{\alpha = 1}^h \langle z_\alpha \rangle\Bigr),
\]
where the factors $\langle x_j \rangle$ ($j \notin I$) and $\langle z_\alpha \rangle$ ($1 \le \alpha \le h$) are infinite cyclic, and let $\pi_N \colon F_{m+h} = F(x_1,\dots,x_m,z_1,\dots,z_h) \twoheadrightarrow \Gamma_{N,I,h}$ send $x_i \mapsto a_i$ ($i \in I$), $x_j \mapsto x_j$ ($j \notin I$), and $z_\alpha \mapsto z_\alpha$. Given two fixed $s$-tuples $P = (P_1,\dots,P_s)$ and $Q = (Q_1,\dots,Q_s)$ in $F_m^s$, let $P^{+h} = (P_1,\dots,P_s,z_1,\dots,z_h)$ and $Q^{+h} = (Q_1,\dots,Q_s,z_1,\dots,z_h)$ in $F_{m+h}^{s+h}$. Define $f_h(N) \in \Z_{\ge 0} \cup \{\infty\}$ to be the minimum multiplication cost in $\Gamma_{N,I,h}^{s+h}$ from $\pi_N(P^{+h})$ to $\pi_N(Q^{+h})$ (charging~$1$ per positive right multiplication and~$0$ for inversions and arbitrary conjugations in $\Gamma_{N,I,h}$), and put $f_\infty(N) = \min_{h \ge 0} f_h(N)$. For each integer $r \ge 1$, let $\tau_r \colon F_{m+h} \to F_{m+h}$ substitute $x_i \mapsto x_i^r$ for every $i \in I$ while fixing $x_j$ ($j \notin I$) and $z_1,\dots,z_h$; define $g_h(r) \in \Z_{\ge 0} \cup \{\infty\}$ to be the minimum multiplication cost in $F_{m+h}^{s+h}$ from $\tau_r(P^{+h})$ to $\tau_r(Q^{+h})$ (allowing conjugators anywhere in $F_{m+h}$), and put $g_\infty(r) = \min_{h \ge 0} g_h(r)$. Set $f_h(\infty)=g_h(1)$, also for the minimum over padding sizes $h$. In the latter case a finite minimum always has a finite witness by well-ordering.

For each $i \in I$, let $E_i \subset \Z_{\ge 1}$ consist of $1$ together with the absolute values $|e|$ of all nonzero $x_i$-syllable exponents $x_i^e$ occurring in the freely reduced words of $P_1,\dots,P_s,Q_1,\dots,Q_s \in F_m$, and for any budget $k \ge 0$ set
\begin{equation}\label{eq:multi-consts}
  J = \max_{i \in I} \sum_{e \in E_i} e, \quad t = 3k + 2s, \quad R = 3^t, \quad D = 2 J R, \quad L = \lcm(1,\dots,2R).
\end{equation}

\begin{theorem}\label{thm:multi-padded}
Use the constants~\eqref{eq:multi-consts}. For each fixed $h\ge0$ take $(f,g)=(f_h,g_h)$, or take $(f,g)=(f_\infty,g_\infty)$ for arbitrary finite marked padding. Then the three budget assertions of Theorem~\ref{thm:budget-test} and both equalities in~\eqref{eq:two-limits} hold for these costs. In particular, boundedness of $f(\lcm(1,\ldots,j))$ for $j\ge2$ is equivalent to $P^{+h}\ac Q^{+h}$ in the free group at the specified padding, or at some finite padding in the minimum case. Transport preserves the witnessing padding and charged choices. The constants are independent of $h$.
\end{theorem}

\begin{proof}
Treat each generator of $\Gamma_{N,I,h}$---namely $a_i$ ($i \in I$), $x_j$ ($j \notin I$), and $z_\alpha$ ($1 \le \alpha \le h$)---as its own cyclic free-product factor, so every element of $\Gamma_{N,I,h}$ has a unique reduced alternating syllable normal form across these $m + h$ factors. Fix $h \ge 0$, $k \ge 0$, and $N > D$, and suppose $f_h(N) \le k$. Extending Lemma~\ref{lem:frame-recording}(1) verbatim from $2$ rows to $s + h$ rows stores each current row $R_\beta = g_\beta U_\beta^{\varepsilon_\beta} g_\beta^{-1}$ ($1 \le \beta \le s + h$), using $3$ binary products for each of the $k' \le k$ paid multiplications (including steps touching spare rows) and $2$ endpoint binary products for each of the \emph{first $s$ rows} ($g_\beta U_\beta^{\varepsilon_\beta} g_\beta^{-1} = \pi_N(Q_\beta)$, $1 \le \beta \le s$), for a total of $3k' + 2s \le 3k + 2s = t$ recorded binary products in $\Gamma_{N,I,h}$.

No endpoint products need to be recorded for the spare rows $\beta = s + \alpha$ ($1 \le \alpha \le h$). Indeed, at the end of the path in $\Gamma_{N,I,h}$, the physical $(s+\alpha)$-th row equals $z_\alpha$, so $g_{s+\alpha} U_{s+\alpha}^{\varepsilon_{s+\alpha}} g_{s+\alpha}^{-1} = z_\alpha$ and hence $U_{s+\alpha} = g_{s+\alpha}^{-1} z_\alpha^{\varepsilon_{s+\alpha}} g_{s+\alpha}$ in $\Gamma_{N,I,h}$. Write $g_{s+\alpha}^{-1} = v_0 z_\alpha^c$ in $\Gamma_{N,I,h}$ where $v_0$ is in reduced alternating normal form and does not end with a $z_\alpha$-syllable ($c \in \Z$). Then $v_0^{-1}$ does not begin with a $z_\alpha$-syllable, so the reduced alternating normal form of $U_{s+\alpha}$ in $\Gamma_{N,I,h}$ is literally the syllable concatenation $v_0 \cdot z_\alpha^{\varepsilon_{s+\alpha}} \cdot v_0^{-1}$. For any collection of odd functions $\phi_i \colon \Z/N\Z \to E$ ($i \in I$), the combined syllable map $\Phi$ leaves $z_\alpha^{\varepsilon_{s+\alpha}}$ fixed and satisfies $\Phi(v_0^{-1}) = \Phi(v_0)^{-1}$, so associativity in the target group gives
\[
  \Phi(U_{s+\alpha}) = \Phi(v_0)\, z_\alpha^{\varepsilon_{s+\alpha}}\, \Phi(v_0)^{-1}
\]
automatically; free conjugation by $\Phi(v_0)^{-1}$ and free inversion (if $\varepsilon_{s+\alpha} = -1$) restore row $s + \alpha$ to $z_\alpha$ at zero cost.

In each of the $\le t$ recorded binary products $X Y = Z$ in $\Gamma_{N,I,h}$, stripping the maximal cancelling interface of inverse syllables leaves at most one pair of adjacent syllables from the \emph{same} cyclic factor across the entire free product. Unselected infinite cyclic factors merge identically without an equation, so if $t_i \ge 0$ merge equations occur in factor $i \in I$, then $\sum_{i \in I} t_i \le t$. Because $N > D = 2 J R \ge 2 \sum_{e \in E_i} e$, every $e \in E_i$ satisfies $0 < e < N/2$: thus $\pi_N(P_\beta)$ and $\pi_N(Q_\beta)$ ($1 \le \beta \le s$) keep the exact syllable structure of the freely reduced words $P_\beta, Q_\beta \in F_m$, and distinct elements of $E_i$ represent distinct non-involution sign classes in $(\Z/N\Z) \setminus \{0\}$. In each factor $i \in I$, imposing the $t_i$ merge equations, the optional involution equation $2 z^{(i)}_{j_0} = 0$ (when $2 \mid N$), and the $|E_i|$ unit-vector pin equations $\phi_i(e) = q e$ ($e \in E_i$) yields an independent linear system $H^{(i)} z^{(i)} = q v^{(i)}$ solved at $E = \Z/N\Z$, $q = 1$.

Write $s_i=\rk_{\Q} H^{(i)}$ and let $m_i$ be its number of columns. Every square minor of $H^{(i)}$ has magnitude at most $2 \cdot 3^{t_i} \le 2R$, and expanding any $(s_i + 1) \times (s_i + 1)$ minor of $(H^{(i)} \mid v^{(i)})$ along $v^{(i)}$ gives magnitude at most $(\sum_{e \in E_i} e) \cdot 2 \cdot 3^{t_i} \le 2 J R = D < N$. Exactly as in Lemma~\ref{lem:minor-smith}, $H^{(i)} z^{(i)} = v^{(i)}$ is rationally consistent; setting any involution variable to zero and solving on the remaining columns yields an integer $1 \le r_i \le 3^{t_i}$ and $y^{(i)} \in \Z^{m_i}$ with $H^{(i)} y^{(i)} = r_i v^{(i)}$; and modular solvability of $H^{(i)} z^{(i)} \equiv v^{(i)} \pmod M$ depends only on $\gcd(M,L)$ and agrees with integral solvability ($q = 1$) when $L \mid M$. Putting
\[
  r := \prod_{i \in I} r_i \qquad \Bigl(1 \le r \le \prod_{i \in I} 3^{t_i} = 3^{\sum_{i \in I} t_i} \le 3^t = R\Bigr)
\]
and scaling $\tilde{y}^{(i)} = (r/r_i) y^{(i)} \in \Z^{m_i}$ gives simultaneous integral solutions $H^{(i)} \tilde{y}^{(i)} = r v^{(i)}$ across all $i \in I$ with a single exponent $r \in [1,R]$. Apply these values to normal forms, leaving every infinite factor unchanged. The pinned syllables give exactly the two substituted endpoints on the original rows. Each recorded product is preserved by its merge equation or cancellation, so the converse frame construction realizes the same charged choices and the spare rows can be restored for free as above. This proves $g_h(r)\le k$. The same argument with solutions modulo $M$ at scale one gives the equal-gcd transfer in both directions. When $L\mid N$ use integral solutions at scale one, with the reverse path implication by projection. Conversely, when $\gcd(M,r) = 1$, choosing $u \in \Z$ with $u r \equiv 1 \pmod M$ and sending $x_i \mapsto a_i^u$ ($i \in I$), $x_j \mapsto x_j$ ($j \notin I$), and $z_\alpha \mapsto z_\alpha$ defines a homomorphism $F_{m+h} \to \Gamma_{M,I,h}$ descending any path for $\tau_r(P^{+h}) \to \tau_r(Q^{+h})$. Because $D$ and $L$ do not depend on $h$, taking the minimum over all $h \ge 0$ yields the identical conclusions for $(f_\infty, g_\infty)$, and the derivation of Theorem~\ref{thm:level-limits}(1) from Theorem~\ref{thm:budget-test} applies unchanged.
\end{proof}

\subsection*{Central quotients of the braid group}
There is another way to impose a finite order in the Akbulut--Kirby
problem. Keep the braid relation in the ambient group and vary the
order of a central element. Only the power row and the marked spare
rows take part in the moves. In particular the braid relation supplies
no extra identity row.

Write
\[
 B=\langle A,D\mid A^2=D^3\rangle,\qquad C=A^2=D^3,\qquad
 x=D^{-1}A,\quad y=AD^{-1}.
\]
Then $C$ is central, $xy=D$ and $xyx=yxy=A$. Conversely, given the
braid relation, $A=xyx=yxy$ and $D=xy$ satisfy $A^2=(xy)^3$ and
recover $x,y$ by the displayed formulas. Set $B_\infty=B$ and
$B_k=B/\langle C^k\rangle$ for integers $k\ge1$. Fix $j\in\Z$ and put
$\mu_j=x^j y^{-(j+1)}$. For each finite $h\ge0$ let
$F_h=F(t_1,\ldots,t_h)$ and $\mathbf t=(t_1,\ldots,t_h)$. At each
level, including $\infty$, use the ordered endpoints
\begin{equation}\label{eq:central-marks}
 (x,\mathbf t)\longrightarrow(\mu_j,\mathbf t)
 \qquad\text{in } B_k*F_h .
\end{equation}
Let $p_h(k)$ be the least number of right products of distinct rows,
or $\infty$ if there is no path. Inversion and conjugation of individual
rows by arbitrary elements of $B_k*F_h$ are free. Each spare must
return to its own letter. No permutation or change of basis is free.
Put $p_*(k)=\min_{h\ge0}p_h(k)$. The subscript $*$ allows a choice
of finite padding and the argument $\infty$ denotes the original group.

\begin{theorem}\label{thm:central-levels}
Let $k,\ell$ be positive integers. Take $p=p_h$ for any fixed
$h\ge0$, or take $p=p_*$. For an integer budget $b\ge0$ put
\[
 T=3b,\qquad M=2\cdot3^T,\qquad L=\lcm(1,\ldots,M).
\]
\begin{enumerate}
\item If $6k>M$, $6\ell>M$ and $\gcd(k,L)=\gcd(\ell,L)$, then
$p(k)\le b$ if and only if $p(\ell)\le b$.
\item If $L\mid k$, then $p(k)\le b$ if and only if $p(\infty)\le b$.
\end{enumerate}
Consequently
\begin{equation}\label{eq:central-sup}
 p(\infty)=\sup_{k\ge1}p(k).
\end{equation}
For this same convention the value is also the cost in $(\prod_{k\ge1}B_k)*F_h$ with diagonal
marks and a single shared tuple of spares.
\end{theorem}

\begin{proof}
\emph{The two coordinates.}
Let $\Delta=C_2*C_3$ have generators $a,d$ of orders two and three,
and define $\sigma\colon\Delta\to\Z/6$ by
$\sigma(a)=3$, $\sigma(d)=2$. Put $E_k=\Z/(6k)$ and $E_\infty=\Z$.
Sending $A,D$ to $(a,3),(d,2)$ identifies
\begin{equation}\label{eq:central-heights}
 B_k \cong \{(w,r)\in\Delta\times E_k\mid
                 \sigma(w)=r\bmod 6\}.
\end{equation}
Indeed, killing $C$ gives $\Delta$, so the kernel of the first
coordinate is generated by $C$. Its image $(1,6)$ detects the
remaining power modulo $k$, or integrally at $\infty$. Multiplying
any lift of $w$ by powers of $C$ gives every allowed second coordinate.
Thus every $B_k$ is infinite, even when $C$ has finite order $k$.
We call $w$ the shape and $r$ the height. In particular $x,y$ have
height one and $\mu_j$ has height $-1$ for every $j$.

\emph{Recording the paid steps.}
Fix a path at a finite level $k$ with at most $b$ products. As in
Lemma~\ref{lem:frame-recording}, write each row as
$g_i V_i^{s_i}g_i^{-1}$ with $s_i=\pm1$, starting from the given
rows $V_i$, positive signs and trivial conjugators. Free moves
change only $g_i,s_i$. For a product into row $i$ from row $m$ put
$u=g_i^{-1}g_m$. We use both old signs and record
\begin{equation}\label{eq:central-step}
 W_1=uV_m^{s_m},\qquad W_2=W_1u^{-1},\qquad W_3=V_i^{s_i}W_2 .
\end{equation}
The new row is $g_i W_3 g_i^{-1}$. Store $V_i=W_3$ with sign $+1$
and keep $g_i$. There are at most $T$ binary products in this table.

\emph{Transport and terminal rows.}
For a target $\ell$, possibly $\infty$, seek an odd map
$\phi\colon E_k\to E_\ell$ with
\[
 \phi(0)=0,\qquad \phi(1)=1,\qquad
 \phi(r)\equiv r\pmod6 .
\]
In reduced words in $B_k*F_h$ replace each coefficient $(w,r)$ by
$(w,\phi(r))$, keep the $F_h$ syllables and multiply in the target.
By~\eqref{eq:central-heights} this defines a map $\Phi$ respecting
inversion and preserving both marks in~\eqref{eq:central-marks}.
For a recorded product cancel the maximal block of whole inverse
syllables at the join as in Lemma~\ref{lem:join-table}. At most one
merge remains. A coefficient merge requires only
$\phi(r)+\phi(s)=\phi(r+s)$, with the sum on the right taken in
$E_k$. The shapes multiply unchanged, even when a height is zero.
Free syllables merge without a condition. Further cancellations
after substitution preserve the equality by associativity.

Given these equations, replay~\eqref{eq:central-step} on the images
of the stored rows. Invert the recipient if $s_i=-1$, prepare the
signed donor by inversion if needed and conjugation by $\Phi(u)$,
multiply once and undo the donor preparation. This produces
$\Phi(W_3)$ at the same price. The conjugator at each step can be
chosen afresh.

No terminal products need recording. For a final row $z$ we have
$V_i=g_i^{-1}z^{s_i}g_i$. Write $g_i^{-1}=v c$ in reduced form with
$c$ the trailing syllable in the factor containing $z$, or $1$
if absent. The nonidentity middle syllable $c z^{s_i} c^{-1}$ lies
between $v$ and $v^{-1}$ without cancellation. For a spare it is
unchanged as a whole element of $F_h$. For $z=\mu_j$ its shape is
conjugated by the shape of $c$ and its height remains $-s_i$.
Oddness and the pin at one therefore give in both cases
\[
 \Phi(V_i)=\Phi(g_i)^{-1} z^{s_i}\Phi(g_i)
\]
with $z$ now taken at the target level. Free moves restore the
prescribed row. This calculation uses the single factor containing
each endpoint row and does not require $\Phi$ to be a homomorphism.

\emph{Lifting with the residues fixed.}
As in Lemma~\ref{lem:minor-smith}, take a variable for each nonzero
height up to sign occurring in the merge triples, including also
$1$ and $3k$. Use zero at zero and oddness for negative representatives.
Add $2z_{3k}=0$ for the unique nonzero involution and $z_1=1$.
Write the system as $Hz=v$ and choose integer representatives $z_0$
including $1$ itself. Then $Hz_0\equiv v\pmod{6k}$. We must retain
$z\equiv z_0\pmod6$.

Each of at most $T$ merge rows has Euclidean norm at most three,
even with repeated variables. The other rows have norms two and one.
Hadamard's inequality bounds every square minor of $H$ by $M$ in
absolute value. For minors involving the last column of $(H\mid v)$, expand along
that column. Its only nonzero entry is one, so the bound still holds.
For $6k>M$, all augmented minors of size $\rk_\Q H+1$ vanish
integrally, since they vanish modulo $6k$. Thus the system is
rationally consistent. In Smith form $UHV=S$, with $U,V$ unimodular,
$c=Uv$ vanishes on zero rows. Each positive diagonal entry $d_i$
divides $L$ since their product divides a nonzero minor of maximal rank.

Set $y_0=V^{-1}z_0$ and seek $z=V(y_0+6w)$. For each positive $d_i$
we need
\begin{equation}\label{eq:central-correction}
 d_i w_i\equiv(c_i-d_i y_{0i})/6\pmod{\ell},
\end{equation}
with equality for the integral target. The congruence $S y_0\equiv c\pmod{6k}$
shows that the right side of~\eqref{eq:central-correction} is
an integer multiple of $k$. At equal gcd with $L$, $\gcd(d_i,\ell)$ divides $k$,
so the congruence is soluble. When $L\mid k$, even $d_i$ divides $k$,
giving an integral solution. In this case $k$ is even, as required
to send $3k$ to zero while preserving its residue. Set the free
coordinates of $w$ to zero. For unused sign pairs take opposite
integer representatives, reduced in the target when finite.
This completes the map.

\emph{Quantifiers.}
Reverse the finite transfer using $6\ell>M$. For $L\mid k$ we
automatically have $6k>M$, and projection from $B$ gives the
converse. Each transfer uses the original $h$. A finite minimum
over padding has a witness by well-ordering, so both assertions
apply also to $p_*$. Projection gives $p(k)\le p(\infty)$. If the
supremum in~\eqref{eq:central-sup} is finite, take that integer as
$b$ and use $k=L$ in part~(2). This proves equality without
interchanging a minimum and a supremum. Finally any path in the
stated product projects to every level, and any path over $B$
maps there diagonally, proving the last assertion.
\end{proof}

The divisibility condition cannot simply be dropped from this
lifting argument. For odd $k$ the involution $3k$ has residue three
and cannot map to an integer of that residue killed by two. Similarly, if
$3\nmid k$, the merge $2k+2k=-2k$ would force the integral value
at $2k$ to be zero, contrary to its residue. These are obstructions
to a particular transport. For example, at $j=-1,0$ the cost is zero
at every level, since the targets are $x^{-1},y^{-1}$ respectively
and conjugation by $A$ interchanges $x$ and $y$.

The companion manuscript \emph{Contractible fillings, signed local
degrees, and Andrews--Curtis moves with fixed relations},
Proposition~9.4 and Corollary~9.5, gives a finite-level construction
with one spare and a lower bound for conjugation by coefficients
alone at $j\ne0,-1$. Its lower bound keeps the frames in $B_k$ and allows
$\phi(1)=1+6q$, shifting the marks to $xC^q$ and $\mu_j C^{-q}$.
Here the pin fixes both marks and the frames may involve free letters.
Thus the lower bound does not apply here. Even for $j=3$ we
leave uniform boundedness with a positive or optimized number of
spares open. The comparison yields no divergence assertion, no
test using arbitrary finite images and no decision for stable
$\AK(3)$.

\subsection*{Counting the spare rows}
We return to the cyclic free factors and the notation of
Theorem~\ref{thm:multi-padded}.

\begin{proposition}\label{prop:k-spares}
In the setting of Theorem~\ref{thm:multi-padded}, for every budget $k \ge 0$, every $N \ge 2$, and every $r \ge 1$, one has $f_\infty(N) \le k \Leftrightarrow f_k(N) \le k$ and $g_\infty(r) \le k \Leftrightarrow g_k(r) \le k$.
\end{proposition}

\begin{proof}
Suppose a path between the projections $\pi_N(P^{+h}),\pi_N(Q^{+h})$ or the substitutions $\tau_r(P^{+h}),\tau_r(Q^{+h})$ uses $k' \le k$ positive right multiplications. At most $k'$ of the $h$ spare rows $s + 1,\dots,s + h$ ever serve as the recipient of a right multiplication. If $h > k$, pick a spare index $\alpha \in \{1,\dots,h\}$ whose row $s + \alpha$ never receives a right multiplication, let $\pi$ be the group retraction killing $z_\alpha$ ($z_\alpha \mapsto 1$) and fixing all remaining generators, and omit coordinate $s + \alpha$ from every tuple along the path. Because row $s + \alpha$ starts at $z_\alpha$ and undergoes only inversions and conjugations, induction along the path gives $\pi(R_{s+\alpha}) = 1$ at every step. Consequently, any right multiplication of another row $R_\beta$ ($\beta \neq s + \alpha$) by $R_{s+\alpha}$ maps under $\pi$ to $\pi(R_\beta)\pi(R_{s+\alpha}) = \pi(R_\beta)$ (an identity step of cost~$0$), while all moves not targeting row $s + \alpha$ project after omitting coordinate $s + \alpha$ to valid moves of no greater multiplication cost between the corresponding projected or substituted endpoints with $h-1$ spares after relabeling (since $z_\alpha$ does not appear in $P,Q$). Repeating this elimination leaves at most $k$ spare rows; if fewer than $k$ remain, appending untouched rows $(z_\beta \mapsto z_\beta)$ reaches padding $k$ at the same cost. The converse follows since padding $k$ is among the choices for the minimum.
\end{proof}

We emphasize that Theorem~\ref{thm:multi-padded} and Proposition~\ref{prop:k-spares} concern the stated marked padding $(P_1,\dots,P_s,z_1,\dots,z_h) \to (Q_1,\dots,Q_s,z_1,\dots,z_h)$ with fixed original rows and no free ambient automorphisms; they supply no bound on $k$ itself.

\section{Verification and Reproducibility}\label{sec:checks}

We give the scope of two separate local Lean comparisons, then describe finite Python checks. No comparison combined the eighteen qualitative targets and the six cost targets. The endpoint checks are separate from both comparisons.

\subsection*{Lean~4 formalization correspondence}

Table~\ref{tab:lean-map} records the eighteen qualitative targets of the standalone Mathlib-only Lean~4 project \lean{AKPivot} (\lean{Frontier.\allowbreak PivotRelation}, \lean{Frontier.\allowbreak BSPivot}, and \lean{Frontier.\allowbreak PivotForms}, built over the fixed-rank ordinary move definitions \lean{Canonical.\allowbreak Defs.\allowbreak ACEquiv} and \lean{Frontier.\allowbreak BSPivot.\allowbreak Reach}) alongside their printed counterparts in this paper.

\begin{table}[!tp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{The eighteen qualitative targets of \lean{AKPivot}. Section~\ref{sec:checks} describes the separate cost proofs.}\label{tab:lean-map}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.43\textwidth}@{}}
\toprule
Lean~4 declaration & Printed statement & Exact formal scope and hypotheses \\
\midrule
\lean{Frontier.\allowbreak PivotRelation.\allowbreak relationAK} & Theorem~\ref{thm:relation-ak}~\eqref{eq:ak-reaches-ab} & All $G$, $a,b \in G$, $n \in \Z$, $\varepsilon_y(r) \neq 0$ or $\varepsilon_x(r) \neq 0$ with $r(a,b) = 1$; rank and uniform-word deductions are paper-only \\
\lean{Frontier.\allowbreak PivotRelation.\allowbreak heightTorsion} & Theorem~\ref{thm:single-pivot}(1), Lemma~\ref{lem:height-torsion} & Finite order of $A \in Q_n$ from $\varepsilon_y(r) \neq 0$, $r(a,b)=1$; explicit divisor $|(n+1)^h - n^h|$ is paper-only \\
\lean{Frontier.\allowbreak PivotRelation.\allowbreak pivotCriterion} & Theorem~\ref{thm:single-pivot}(3), Lemma~\ref{lem:pivot-torsion} & Finite order of $A \in Q_n$ implies $\AK_n \ac (a,b)$ and (under $\langle a,b\rangle = G$, $w \in \ncl{a}_G$) $(D_n, b^{-1}w) \ac (a,b)$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak oneCommutator} & Theorem~\ref{thm:single-pivot}(2)(a), Prop.~\ref{prop:commutator-criteria}(1) & All $G$, $a,b \in G$, $n \in \Z$: $[a,bab^{-1}] \in \ncl{D_n}_G \Rightarrow \AK_n(a,b) \ac (a,b)$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak torsionLevel} & Corollary~\ref{cor:finite-order} ($n,N \ge 1$) & Natural $n,N \ge 1$ with $a^N = 1$ in $G$ gives $\AK_n(a,b) \ac (a,b)$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak millerSchuppCriterion} & Theorem~\ref{thm:single-pivot}(2)(b), Prop.~\ref{prop:commutator-criteria}(2) & All $n \in \Z$ under $\langle a,b\rangle = G$, $w \in \ncl{a}_G$, and $[\ncl{a}_G,\ncl{a}_G] \subseteq \ncl{D_n}_G$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak millerSchuppTorsion} & Theorem~\ref{thm:single-pivot}(3) ($n,N \ge 1$) & Natural $n,N \ge 1$, $a^N = 1$, $\langle a,b\rangle = G$, $w \in \ncl{a}_G \Rightarrow (D_n,b^{-1}w) \ac (a,b)$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak crossing} & Lemma~\ref{lem:crossing-residue}(1) & Crossing $a^{(n+1)t}$ past $b$ and $a^{nt}$ past $b^{-1}$ inside $u\cdots v$ beside $D_n$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak residue} & Theorem~\ref{thm:index-three}(1), Lemma~\ref{lem:crossing-residue}(2) & $(n+1)\mid \Delta p$ and $n \mid \Delta q$ give $(B(p,q,k),D_n) \ac (B(p',q',k'),D_n)$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak twoCycle} & Theorem~\ref{thm:index-three}(1), Lemma~\ref{lem:crossing-residue}(3) & $\AK_n(a,b) \ac (B(-(2n+1),2n+1,0), D_n)$ for all $n \in \Z$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak smallPivots} & Theorem~\ref{thm:index-three}(1), Prop.~\ref{prop:small-and-ak3}(1) & $(B(p,q,k),D_1) \ac (a,b)$ and $(B(p,q,k),D_2) \ac (a,b)$ in any $G$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak onlyAK3} & Theorem~\ref{thm:index-three}(2), Prop.~\ref{prop:small-and-ak3}(2) & In $F_2$, trivial outside $(1,1),(3,2) \bmod (4,3)$; equivalent to $\AK(3) \ac (x,y)$ on $(1,1),(3,2)$ \\
\lean{Frontier.\allowbreak BSPivot.\allowbreak residual} & Theorem~\ref{thm:index-three}(3), Prop.~\ref{prop:residual}(2) & $[x,yxy^{-1}] \notin \ncl{D_3(x,y)}_{F_2}$; violates both commutator hypotheses without deciding $\AK(3)$ \\
\lean{Frontier.\allowbreak PivotForms.\allowbreak patternResidue} & Proposition~\ref{prop:pattern-finite}(1) & Fixed $b^{\pm 1}$ signs ($d = u+1$): $(n(n+1))^u \mid \Delta e_i$ beside $D_n$ ($n \in \Z$) \\
\lean{Frontier.\allowbreak PivotForms.\allowbreak millerSchuppFinite} & Proposition~\ref{prop:pattern-finite}(2) & In $F_2$, $n \ge 1$, $\varepsilon_y(r) = -1$: $(D_n,r) \ac (D_n,\mathrm{letters}(l))$ with $|l| \le |r|_{\mathrm{red}}$, $e \in [0,(n(n+1))^u)$ \\
\lean{Frontier.\allowbreak PivotForms.\allowbreak torusResidue} & Proposition~\ref{prop:torus-finite}(1) & Nonzero $m,n \in \Z$: entrywise mod-$(m,n)$ match and equal $n\Sigma e + m\Sigma f$ beside $a^m b^{-n}$ \\
\lean{Frontier.\allowbreak PivotForms.\allowbreak torusFinite} & Proposition~\ref{prop:torus-finite}(2) & Positive $m,n \ge 1$, nonempty $l$ ($|l|=k$): $|e'_i| \le m(2k+1)+|d|$, $0 \le f'_i < n$ beside $a^m b^{-n}$ \\
\lean{Frontier.\allowbreak PivotForms.\allowbreak oneTwo} & Theorem~\ref{thm:single-pivot}(3), Prop.~\ref{prop:commutator-criteria}(3) & Unconditional $(D_1(a,b), b^{-1}w) \ac (a,b)$ when $\langle a,b\rangle = G$ and $w \in \ncl{a}_G$ \\
\bottomrule
\end{tabular}
\end{table}

For these eighteen targets, a local Lean~4.34.1 replay checked the locked statements and proofs using \lean{lean4lean} and a signature comparator. Axiom reports list only \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. The standalone Lean~4.37.1 port has recorded comparator checks with the default kernel, \lean{NanoDa} and \lean{con-ron}. Its challenge contains placeholders for comparison, and its solution supplies the proofs. The original \lean{PivotRelation} tests caught two of seven mutations in one test set and two of five in another. In the latter they missed deletion of generation, deletion of partner membership and reversal of the partner product. The supplemented tests caught all seven and all five, respectively.

\subsection*{Cyclic costs in Lean~4.37.1}
The separate \lean{H21} development uses index zero for $\Gamma_\infty$ and extended natural costs. It treats every integer $n$ and each endpoint convention of Definition~\ref{def:costs} separately. A trace records the recipients of the charged products in order, which also determines their donors. Conjugators and flexible flanks may use the unpowered letter $x$. The two universal properties identify the free product at index zero with the earlier free group on two generators. This identification remains a paper argument.

\begin{itemize}
\item \lean{descent}, \lean{traceTransfer} and \lean{budgetTest} together prove Theorem~\ref{thm:budget-test}. In fact a trace of length at most $k$ at $N>D$ transfers unchanged to any $M\ge2$ with $\gcd(M,L)\mid\gcd(N,L)$. The proof uses a maximal minor and a congruence correction. It does not establish the general solvability assertion of Lemma~\ref{lem:minor-smith}.
\item \lean{levelLimits} proves attainment and~\eqref{eq:two-limits}, including infinite values. The prime limit and lower limit are the minimum over positive powers. The upper limit and supremum over $N\ge2$ are $g(1)$. The theorem \lean{towerLimit} gives convergence to $g(1)$ along both the lcm and factorial sequences. It completes Theorem~\ref{thm:level-limits}(1) by equating the existence of one finite budget for all $m\ge2$ on the lcm tower with ordered free reachability.
\item If every $g(r)$ for $r\ge1$ is infinite, \lean{growth} gives divergence and $N\le D$ whenever $N\ge2$ and $f(N)\le k$. This is the integer step in~\eqref{eq:log-lower}. Taking logarithms, the density and decision arguments, the odd-level bounds~\eqref{eq:ak3-upper} and Section~\ref{sec:multi} remain paper arguments. Neither ordinary nor stable $\AK(3)$ is decided.
\end{itemize}

The local comparison of these six targets used the default kernel, with separate checks by \lean{con-ron}, \lean{NanoDa} and \lean{lean4lean}. A separate compilation checked the proofs and all six types. Outside the export, \lean{Controls.\allowbreak endpointGap} proves $c_0(2)=1<d_0(2)$. A second control combines this lower bound with the two products in Example~\ref{ex:endpoint-gap} to prove $d_0(2)=2$.

The original cost tests caught seven initial mutations but only one of thirteen further mutations of the specification. The supplemental tests in \lean{Guards} passed on the original statements and rejected all thirteen variants. Some compare expressions literally and can reject equivalent reformulations. These probes test particular errors and do not certify fidelity.

\subsection*{Reproducible finite computational cross-checks}

The Python~3 scripts use the standard library, project inputs and archived file hashes. Their checks include the following.
\begin{enumerate}
\item \emph{Permutation and finite controls.} Test the inverse formulas and $\beta\alpha^3=\alpha^4\beta$ on $[-60,60]\times[0,40]$ in $\Z\times\N$, including the two unequal outputs at $(2,0)$. Test also the affine action, a directed search in $S_3$, generation and normal closure in $A_5$, and modular evaluations in $\Z/9\Z$.
\item \emph{Explicit $C_N * \Z$ upper-bound paths.} Represent elements of $\Gamma_N = C_N * \Z$ in reduced alternating syllable normal form and test step-by-step conjugacy to the active donor row (or its inverse) for all $s + 6$ flexible steps and $s + 6 + |1-u|$ ordered steps of Proposition~\ref{prop:explicit-upper} across sixteen levels $N = 4s \pm 1 \in [3, 401]$ (including every column of Table~\ref{tab:sample-levels}), including a negative conjugacy control.
\item \emph{Linear systems and lifting.} Compare $14{,}175$ one-variable and $10{,}750$ two-variable modular tests with direct enumeration. The latter use $430$ sampled systems and $25$ moduli each, and check bounds on determinantal divisors. Test forced denominators $2^k$ for $1\le k\le10$, three inconsistent integral lifts at small orders and $5{,}810$ recorded products including even-order examples.
\item \emph{Central orders.} Replay signed products with mixed conjugators between two powers of two and between two powers of three in both directions for $j=-3,2,3$. Check terminal conjugacies with both signs and test the effect of removing the pin at one. These are checks of the transport argument, independent of the Lean comparisons.
\end{enumerate}
A separate normal-form calculation checked the conjugators and donor signs in Proposition~\ref{prop:explicit-upper}. These examples supply no lower bound beyond the written arguments.

\clearpage\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{AK1985}
Selman Akbulut and Robion Kirby, \emph{A potential smooth counterexample in
  dimension 4 to the {P}oincar\'e conjecture, the {S}choenflies conjecture, and
  the {A}ndrews--{C}urtis conjecture}, Topology \textbf{24} (1985), no.~4,
  375--390, DOI 10.1016/0040-9383(85)90010-2.

\bibitem{AC1965}
J.~J. Andrews and M.~L. Curtis, \emph{Free groups and handlebodies}, Proc.
  Amer. Math. Soc. \textbf{16} (1965), no.~2, 192--195, DOI 10.2307/2033843.

\bibitem{Softspace}
{Aquarius Lab} and Merlin Numa, \emph{softspace-math: computer-assisted proofs,
  constructive bounds, and pure-kernel {Lean} 4.37.1 certificates}, Software,
  Zenodo version 1.0.0, DOI 10.5281/zenodo.25551609, 2026, Signed divisor
  statement read in a local copy identified as version 1.0.1, file
  \path{lean/andrews_curtis/MS_ExtendedFamilies.lean}, lines 438 and
  1050--1070. This paper cites that work and includes none of its files.

\bibitem{Barez2026}
Sayed Barez, \emph{A negative answer to the generalized {A}ndrews--{C}urtis
  conjecture}, Hexagon preprint 2612.10896v1, 2026, 29 December 2026,
  \url{https://hexagonmath.org/2612.10896v1}.

\bibitem{BS1962}
Gilbert Baumslag and Donald Solitar, \emph{Some two-generator one-relator
  non-{H}opfian groups}, Bull. Amer. Math. Soc. \textbf{68} (1962), no.~3,
  199--201, DOI 10.1090/S0002-9904-1962-10745-9.

\bibitem{BKR2026}
R.~{\.I}nan{\c{c}} Baykur, Robion Kirby, and Daniel Ruberman, \emph{{K3}: A new
  problem list in low-dimensional topology}, Preliminary edition, American
  Mathematical Society, 2026.

\bibitem{BLM2005}
Alexandre~V. Borovik, Alexander Lubotzky, and Alexei~G. Myasnikov, \emph{The
  finitary {A}ndrews--{C}urtis conjecture}, Infinite Groups: Geometric,
  Combinatorial and Dynamical Aspects, Progr. Math., vol. 248, Birkh\"auser,
  Basel, 2005, arXiv:1103.1295v1, pp.~15--30.

\bibitem{Bridson2015}
Martin~R. Bridson, \emph{The complexity of balanced presentations and the
  {A}ndrews--{C}urtis conjecture}, Preprint, arXiv:1504.04187v1, 2015.

\bibitem{CRK2011}
Montserrat Casals-Ruiz and Ilya Kazachkov, \emph{On systems of equations over
  free products of groups}, J. Algebra \textbf{333} (2011), no.~1, 368--426,
  arXiv:0903.2096v1, DOI 10.1016/j.jalgebra.2010.09.044.

\bibitem{DG2010}
Fran{\c{c}}ois Dahmani and Vincent Guirardel, \emph{Foliations for solving
  equations in groups: free, virtually free, and hyperbolic groups}, J. Topol.
  \textbf{3} (2010), no.~2, 343--404, arXiv:0901.1830v2, DOI
  10.1112/jtopol/jtq010.

\bibitem{GM2025}
Robert~H. Gilman and Alexei~G. Myasnikov, \emph{{A}ndrews--{C}urtis groups}, J.
  Groups Complex. Cryptol. \textbf{16} (2025), no.~1, 7:1--7:7, Issue dated
  2024, published July 2025.

\bibitem{Guyot2018}
Luc Guyot, \emph{On {A}ndrews--{C}urtis conjectures for soluble groups},
  Internat. J. Algebra Comput. \textbf{28} (2018), no.~1, 97--113,
  arXiv:1612.06912v2, DOI 10.1142/S0218196718500054.

\bibitem{Lackenby2026}
Marc Lackenby, \emph{The stable {A}ndrews--{C}urtis conjecture and thickenable
  presentations of the trivial group}, Preprint, arXiv:2606.06122v1, 2026.

\bibitem{Levitt2007}
Gilbert Levitt, \emph{On the automorphism group of generalized
  {B}aumslag--{S}olitar groups}, Geom. Topol. \textbf{11} (2007), no.~1,
  473--515, arXiv:math/0511083v1, DOI 10.2140/gt.2007.11.473.

\bibitem{Lisitsa2025}
Alexei Lisitsa, \emph{Stable {A}ndrews--{C}urtis trivialization of
  {$\mathrm{AK}(3)$} revisited. {A} case study using automated deduction},
  Preprint, arXiv:2501.18601v1. Published version, J. Comput. Algebra
  \textbf{16}, 100041, DOI 10.1016/j.jaca.2025.100041, 2025.

\bibitem{LS1977}
Roger~C. Lyndon and Paul~E. Schupp, \emph{Combinatorial group theory},
  Ergebnisse der Mathematik und ihrer Grenzgebiete, vol.~89, Springer-Verlag,
  Berlin--New York, 1977.

\bibitem{MM2001}
Alexei~D. Miasnikov and Alexei~G. Myasnikov, \emph{Balanced presentations of
  the trivial group on two generators and the {A}ndrews--{C}urtis conjecture},
  Groups and Computation, III (Columbus, OH, 1999), Ohio State Univ. Math. Res.
  Inst. Publ., vol.~8, de Gruyter, Berlin, 2001, arXiv:math/0304305v1, DOI
  10.1515/9783110872743.257, pp.~257--264.

\bibitem{MS1999}
Charles~F. Miller, III and Paul~E. Schupp, \emph{Some presentations of the
  trivial group}, Groups, Languages and Geometry (South Hadley, MA, 1998),
  Contemp. Math., vol. 250, Amer. Math. Soc., Providence, RI, 1999, DOI
  10.1090/conm/250/03848, pp.~113--115.

\bibitem{Myasnikov1984}
A.~G. Myasnikov, \emph{Extended {N}ielsen transformations and triviality of a
  group}, Mat. Zametki \textbf{35} (1984), no.~4, 491--495, English transl. in
  \emph{Math. Notes} \textbf{35} (1984), no.~4, 258--261.

\bibitem{MMS2002}
Alexei~D. Myasnikov, Alexei~G. Myasnikov, and Vladimir Shpilrain, \emph{On the
  {A}ndrews--{C}urtis equivalence}, Combinatorial and Geometric Group Theory
  (New York, 2000/Hoboken, NJ, 2001), Contemp. Math., vol. 296, Amer. Math.
  Soc., Providence, RI, 2002, arXiv:math/0302080v1, pp.~183--198.

\bibitem{PU2019}
Dmitry Panteleev and Alexander Ushakov, \emph{Conjugacy search problem and the
  {A}ndrews--{C}urtis conjecture}, Groups Complex. Cryptol. \textbf{11} (2019),
  no.~1, 43--60, arXiv:1609.00325v1, DOI 10.1515/gcc-2019-2005.

\bibitem{SadofschiCosta2026}
Iv\'an Sadofschi~Costa, \emph{Counterexamples to the relative
  {A}ndrews--{C}urtis conjecture}, Preprint, arXiv:2612.45227v1, 2026.

\bibitem{Sela2010}
Zlil Sela, \emph{Diophantine geometry over groups {X}: {T}he elementary theory
  of free products of groups}, Preprint, arXiv:1012.0044v1, 2010.

\bibitem{Shehper2024}
Ali Shehper, Anibal~M. Medina-Mardones, Lucas Fagan, Bart{\l}omiej Lewandowski,
  Angus Gruen, Yang Qiu, Piotr Kucharski, Zhenghan Wang, and Sergei Gukov,
  \emph{What makes math problems hard for reinforcement learning: a case
  study}, Preprint, arXiv:2408.15332v2 (revised 11 February 2025), 2024.

\bibitem{WA2026}
Nahom Woldegebriel and Bruck Aregai, \emph{Ordinary {A}ndrews--{C}urtis
  reductions for {$\mathrm{AK}(3)$} and the {M}iller--{S}chupp family}, Version
  1.0, Zenodo, DOI 10.5281/zenodo.25593218, 2026, 23 December 2026.

\end{thebibliography}

\end{document}